\documentclass[11pt]{article}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{enumitem,longtable,booktabs,array,geometry}
\usepackage{graphicx}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}[section]

\newcommand{\Z}{\mathbb Z}
\newcommand{\R}{\mathbb R}
\newcommand{\Q}{\mathbb Q}
\newcommand{\F}{\mathcal F}
\DeclareMathOperator{\ord}{ord}
\DeclareMathOperator{\osc}{osc}
\providecommand{\tightlist}{\setlength{\itemsep}{0pt}\setlength{\parskip}{0pt}}
\title{Fuglede's conjecture in the cyclic group of order \(P^2Q^2R\)}
\author{\includegraphics[height=1.55em]{author-name.pdf}} 
\date{7 December 2026}
\begin{document}
\maketitle
\begin{abstract}
Let \(P,Q,R\) be pairwise distinct primes. We prove that a nonempty subset of the cyclic group of order \(P^2Q^2R\) is spectral if and only if it tiles by translations. The result covers every ordering of the primes and all placements of the prime two. The companion Lean development proves the full equivalence for the actual finite Fourier characters and unique translational decompositions.
\end{abstract}
\paragraph{AI disclosure.} The mathematical arguments and Lean formalization were produced with AI agents under human direction. No independent human verification is claimed.

\tableofcontents

\section{The claim and how the cases fit}\label{sec:case-roadmap}
Let \(P,Q,R\) be distinct primes and let \(N=P^2Q^2R\), with the squared coordinates labeled so \(P<Q\). The claim is that a nonempty subset of \(\mathbb Z_N\) is spectral if and only if it tiles by translations. All reductions and handwritten arguments in this draft are for the actual sets and their ordinary Fourier characters, rather than a relaxation with additional axioms.

\paragraph{Tiling to spectrality.} A tiling pair \(A\oplus T=\mathbb Z_N\) satisfies \(\lvert A\rvert\lvert T\rvert=N\), so \(R\) cannot divide both sizes. Corollary~6.2 of \L{}aba--Londner~\cite{LLmethods} therefore gives (T2) directly at period \(N\), and tiles satisfy (T1) by Coven--Meyerowitz~\cite{CM1999}. The finite construction behind \L{}aba's spectral implication is explicit. In a CRT coordinate \(\mathbb Z_{\ell^a}\), let the frequency digits run through all numbers \(\sum_{j\in E_\ell}d_j\ell^{a-j}\), with \(0\le d_j<\ell\) and \(E_\ell=\{1\le j\le a:A[\ell^j]=0\}\). The product of these digit sets has size \(\lvert A\rvert\) by (T1). For each difference of distinct frequencies, the largest differing digit label \(j\) in each differing coordinate yields exact order \(\ell^j\) there, with no cancellation in the least significant differing position. The order of the full difference is the product of those prime powers from different primes. By (T2) it is a Fourier zero of \(A\), giving orthogonality.

\paragraph{Spectral to tiling: first reductions.} A spectral pair of size \(m\) missing any odd prime of the group projects injectively past that entire prime power by the Gram argument below, and the known two-prime theorem applies. An injective spectral projection lifts a tiling by taking the full inverse image of a complement. Proper cosets and periodic members reduce to known smaller groups, with a common complement proved for the latter. Cardinality bounds come from the \(s\)-adic tree: if \(s^a\parallel N\), each fiber over the other coordinates has at most \(s^{\min(a,v_s(m))}\) points, since each branching level forces a different \(s\)-power zero of the other member. If \(N/\gcd(N,m)\) is a prime power, the same tree-saturation argument gives a common complement (Fallon--Kiss--Mayeli--Somlai, Proposition 4.2).

\paragraph{Odd groups.} Once all three primes divide \(m\), these bounds leave only \(m=kPQR\), \(1\le k<P\), with \(P,Q\nmid k\), except for the already resolved prime-power coindices and the full group. For \(k=1\), use the both-nonzero top reduction, the both-zero balanced cases, and the lone-top cases, including the central-column capacity argument in the largest-singleton low-zero signature. For \(2\le k<P\), use the characteristic-\(Q\) argument for both-top-zero pairs and the center/arm bound for a lone nonzero top; the both-nonzero top reduction again applies.

\paragraph{The singleton prime 2.} Assume \(P,Q\) odd. The cases of odd cardinality in \(\mathbb Z_{2P^2Q^2}\), the balanced even size \(2PQ\), and the nondivisors \(2kPQ\) are treated in Sections~\ref{squarefree-prime-r2-odd-cardinality-no-nondivisors} through~\ref{other-singleton-orders-balanced-size-and-both-top-modes-zero}. The same tree argument again disposes of the prime-power coindices. In this ordering, any top nonzero mode reduces to a proper coset, so none of the two-top-zero arguments makes an additional hypothesis at the level of the final claim.

\paragraph{The squared prime 2.} Write \(P=2\). At even size not missing either odd prime, the tree bound leaves only the balanced size \(2QR\), besides prime-power coindices. Its checkerboard cases are ruled out below, and the checkerboard-free line and lone-top arguments then apply. At odd size, projection forgetting 4 is injective and gives \(m\le Q^2R\). Equality tiles by saturation; otherwise \(m=kQR,\ k\) odd and \(k<Q\). The \(k=1\) checkerboard argument and the direct nondivisor packing proof cover these cases.

\medskip
\noindent\emph{Verification status.} The exact equivalence for nonempty subsets of the cyclic group is proved by the Lean declaration \texttt{FugledeP2Q2R.fuglede\_p2q2r}. The proof uses ordinary finite Fourier characters and unique translational decompositions, and Lean reports only \texttt{propext}, \texttt{Classical.choice}, and \texttt{Quot.sound}. Both smaller cyclic spectral-to-tiling results needed by the forward argument are also proved in the development. The reverse argument reduces at the squarefree prime and checks the bounded two-square mixed vanishing, rather than assuming a general (T2) theorem. The accompanying Python checks verify selected symbolic identities and are not read by the Lean proof. This reports the Lean build and axiom audit, not a completed Palomar registry verification.

\section{Preliminaries and Notation}\label{sec:prelim}

Let $N = p^2 q^2 r$ with distinct primes $p,q,r$, and identify $\Z_N \cong \Z_{p^2} \times \Z_{q^2} \times \Z_r$ via the Chinese Remainder Theorem. For any subset $A \subseteq \Z_N$, its mask polynomial is $A(X) = \sum_{a \in A} X^a \in \Z[X]$. For a divisor $d \mid N$, we write $A[d] = 0$ if $\Phi_d(X) \mid A(X)$ (equivalently $A(\zeta_d) = 0$ for a primitive $d$-th root of unity $\zeta_d$), and $A[d] \neq 0$ otherwise. By Galois invariance of $\Phi_d$, $A[d] = 0$ if and only if $\widehat{\mathbf{1}_A}(\xi) = 0$ for every $\xi \in \Z_N$ of exact order $d$.

A pair $(A, B)$ of subsets of $\Z_N$ is a \emph{spectral pair} if and only if $|A| = |B|$ and for every $b \neq b' \in B$, writing $d = \ord(b - b')$, one has $A[d] = 0$ (equivalently, $\ord(a - a') = d \implies B[d] = 0$ for all $a \neq a' \in A$). In particular:
\begin{itemize}
  \item $A[p] = 0 \iff |A_{u \bmod p}| = |A|/p$ for all $u \in \Z_p$ (equidistribution mod~$p$); similarly for $q$ and $r$.
  \item $A[p] = A[p^2] = 0 \implies p^2 \mid |A|$; similarly $A[q] = A[q^2] = 0 \implies q^2 \mid |A|$.
  \item $A[d] \neq 0 \implies (B - B)$ contains no element of exact order $d$.
\end{itemize}

We use the unnormalized transform $\widehat f(\xi)=\sum_{x\in\Z_N}f(x)e^{-2\pi i x\xi/N}$, unnormalized convolution, and $\langle f,g\rangle=\sum_x f(x)\overline{g(x)}$, so Parseval has factor $1/N$. The normalized autocorrelation is $a=|A|^{-1}(\mathbf{1}_A*\mathbf{1}_{-A})$, with $a(0)=1$, $a\ge0$, $\widehat a\ge0$ and $\widehat a(0)=|A|$. A \emph{positive-definite (PD) weak tiling} is $w\ge0$ with $w(0)=1$, $\widehat w\ge0$, and $\mathbf{1}_A*w=1$ (equivalently, $\mathbf{1}_A*w\le1$ and $\widehat w(0)=N/|A|$ by summing the inequality). For a spectral pair $(A,B)$, take $w(x)=|\widehat{\mathbf{1}_B}(x)|^2/|A|^2$. Then $\widehat w=N|A|^{-2}(\mathbf{1}_B*\mathbf{1}_{-B})$, $\widehat w(0)=N/|A|$, and spectral orthogonality gives $\widehat{\mathbf{1}_A}\widehat w=0$ away from $0$. The value at $0$ is $N$, proving $\mathbf{1}_A*w=1$ by inversion. The same product support condition follows from the convolution identity for general PD weak tilings. Thus for radial $f\ge0$ with $\widehat f(0)=N$ and with nonzero frequencies only at orders $d$ for which $A[d]\ne0$, Parseval gives the \emph{Delsarte upper bound}
\begin{equation}\label{eq:delsarte-w}
  \frac{N}{|A|} = \langle f, w \rangle \ge f(0)\, w(0) = f(0) \qquad \Longrightarrow \qquad |A| \le \frac{N}{f(0)}.
\end{equation}
Dually, for any $g : \Z_N \to \R_{\ge 0}$ with $g(0) = 1$ and $\widehat{g}(d) \le 0$ for all $d \neq 1$ with $A[d] \neq 0$, we have the \emph{Delsarte lower bound}
\begin{equation}\label{eq:delsarte-a}
  1 = g(0) a(0) \le \langle g, a \rangle \le \frac{\widehat{g}(0) |A|}{N} \qquad \Longrightarrow \qquad |A| \ge \frac{N}{\widehat{g}(0)}.
\end{equation}

We use the standard radial basis characters on $\Z_{p^2} \times \Z_{q^2} \times \Z_r$:
\begin{align*}
  u_p(x) &= \begin{cases} p - 1 & x = 0, \\ -1 & p \mid x,\, x \neq 0, \\ 0 & p \nmid x, \end{cases} &
  v_p(x) &= \begin{cases} p - 1 & p \mid x, \\ -1 & p \nmid x, \end{cases} &
  u_r(z) &= \begin{cases} r - 1 & z = 0, \\ -1 & z \neq 0, \end{cases}
\end{align*}
and analogously $u_q, v_q$ on $\Z_{q^2}$. Note that $u_p, v_p, u_q, v_q, u_r$ have Fourier transforms supported purely on frequencies of exact order $p^2, p, q^2, q, r$ respectively, and satisfy the identities $u_p v_p = (p - 1) u_p$ and $u_q v_q = (q - 1) u_q$. We also set $h_p := 1 + u_p \ge 0$ (supported on $\{1, p^2\}$ in Fourier space, $h_p(0) = p$) and $h_q := 1 + u_q \ge 0$ (supported on $\{1, q^2\}$, $h_q(0) = q$).

We recall the two-prime vanishing-sum theorem of Lam and Leung~\cite[Theorem~3.3]{LamLeung2000}: on any two-prime cyclic group $\Z_{p^a q^b}$, a nonnegative multiset $M$ satisfies $\Phi_{p^a q^b} \mid M$ if and only if $M$ is a nonnegative integer linear combination of $p$-cycles (cosets of $p^{a-1}\Z_{p^a} \times \{0\}$) and $q$-cycles (cosets of $\{0\} \times q^{b-1}\Z_{q^b}$).

Finally, we write $\F(\Z_N)$ for the collection of all non-tiling spectral subsets of $\Z_N$, and $\F_{\max}(\Z_N)$ for the subsets of $\F(\Z_N)$ of maximal cardinality.

\section{Spectral Twisted-Block Elimination and Rank--Trace Dichotomy}\label{sec:twisted-rank}

Write $\Z_{p^2 q^2 r} \cong \Z_{p^2} \times \Z_{q^2} \times \Z_r$. For each $(u, w) \in \Z_p \times \Z_q$, define the \emph{$(u, w)$-fiber}
\[
  B_{u, w} := \bigl\{(x, y, z) \in \Z_p \times \Z_q \times \Z_r : (u + xp, w + yq, z) \in B\bigr\} \subseteq \Z_p \times \Z_q \times \Z_r.
\]
Because $\{\zeta_{p^2}^u \zeta_{q^2}^w : 0 \le u < p,\ 0 \le w < q\}$ is a $\Q(\zeta_p, \zeta_q, \zeta_r)$-basis of $\Q(\zeta_{p^2}, \zeta_{q^2}, \zeta_r)$, the top-order vanishing condition $B[p^2 q^2 r] = 0$ is equivalent to
\begin{equation}\label{eq:fiber-vanishing}
  B_{u,w}(\zeta_p, \zeta_q, \zeta_r) = 0 \qquad \text{for every } (u, w) \in \Z_p \times \Z_q.
\end{equation}
Similarly, $B[p^2 q^2] = 0$ is equivalent to $B_{u,w}(\zeta_p, \zeta_q, 1) = 0$ for every $(u, w) \in \Z_p \times \Z_q$.

A fiber $M = B_{u, w}$ satisfying~\eqref{eq:fiber-vanishing} is called a \emph{three-dimensional twisted block} if $M$ cannot be written as a disjoint union of full $p$-lines ($\Z_p \times \{y\} \times \{z\}$), full $q$-lines ($\{x\} \times \Z_q \times \{z\}$), and full $r$-lines ($\{x\} \times \{y\} \times \Z_r$).

\begin{theorem}[Disjoint-Slice Oscillation Lemma]\label{thm:thmA}
Let $p,q,r$ be distinct primes with $r$ odd in part~(1), and let $M \subseteq \Z_p \times \Z_q \times \Z_r$ be any $0$--$1$ subset satisfying $M(\zeta_p, \zeta_q, \zeta_r) = 0$ (no spectral-pair hypothesis is required).
\begin{enumerate}
  \item If the $z$-slices $M_z \subseteq \Z_p \times \Z_q$ ($z \in \Z_r$) are pairwise disjoint (equivalently, $M - M$ avoids order $r$), then $M$ has \emph{no} three-dimensional twisted blocks; moreover, $M$ consists either purely of $k_p \le q$ disjoint $p$-lines or purely of $k_q \le p$ disjoint $q$-lines (in particular, $|M| \le pq$). Consequently, for any spectral pair $(A, B)$ in $\Z_{p^2 q^2 r}$ with $B[p^2 q^2 r] = 0$ and $A[r] \neq 0$, every fiber $B_{u,w}$ is pure $p$-lines or pure $q$-lines and $|B| \le p^2 q^2$.
  \item Symmetrically, if $M - M$ avoids order $q$ (e.g., $A[q] \neq 0$), then $M$ consists purely of $p$-lines or purely of $r$-lines. If $p \ge 3$ and $M - M$ avoids order $p$ (e.g., $A[p] \neq 0$), then $M$ consists purely of $q$-lines or purely of $r$-lines.
  \item If $p = 2$ and $M - M$ avoids order $2$ (e.g., $A[2] \neq 0$), then $M$ is either pure $q$-lines, pure $r$-lines, or an exact \emph{$2$-box checkerboard}
  \[
    M = \bigl(\{0\} \times Y_0 \times Z_0\bigr) \sqcup \bigl(\{1\} \times Y_0^c \times Z_0^c\bigr)
  \]
  with $\emptyset \subsetneq Y_0 \subsetneq \Z_q$ and $\emptyset \subsetneq Z_0 \subsetneq \Z_r$.
\end{enumerate}
\end{theorem}

\begin{proof}
We prove~(1); parts~(2) and~(3) follow identically by permuting the roles of $r, q, p$. Write $M_z := \{(x, y) \in \Z_p \times \Z_q : (x, y, z) \in M\}$ for $z \in \Z_r$. By hypothesis $M_0, \dots, M_{r-1}$ are pairwise disjoint, and $M(\zeta_p, \zeta_q, \zeta_r) = 0$ implies $M_z(\zeta_p, \zeta_q) = \alpha$ is independent of $z \in \Z_r$.

Suppose $\alpha \neq 0$. Then every $M_z$ is nonempty. For each $z \neq 0$, let $h_z := \mathbf{1}_{M_z} - \mathbf{1}_{M_0} : \Z_p \times \Z_q \to \{-1, 0, 1\}$. Since $h_z(\zeta_p, \zeta_q) = 0$ and $\gcd(p, q) = 1$, by Lam--Leung~\cite{LamLeung2000} there exist integer-valued functions $r_z : \Z_p \to \Z$ and $c_z : \Z_q \to \Z$ such that $h_z(x, y) = r_z(x) + c_z(y)$. Because $M_z$ and $M_0$ are nonempty and disjoint, $\max h_z = 1$ and $\min h_z = -1$, so
\[
  \osc(r_z) + \osc(c_z) = \max h_z - \min h_z = 2.
\]
If $\osc(c_z) = 0$, then $h_z(x, y)$ depends only on $x$, so $M_0 = \{h_z = -1\}$ is a union of full $q$-lines, giving $\alpha = M_0(\zeta_p, \zeta_q) = 0$, contradiction. Symmetrically $\osc(r_z) = 0$ is impossible. Hence $\osc(r_z) = \osc(c_z) = 1$. Shifting by a constant, we may take $r_z \in \{0, 1\}$ and $c_z \in \{-1, 0\}$. Setting $X_0 := \{r_z = 0\}$ and $Y_0 := \{c_z = -1\}$, we obtain $M_0 = \{h_z = -1\} = X_0 \times Y_0$ and therefore
\[
  M_z = \{h_z = +1\} = X_0^c \times Y_0^c.
\]
The right-hand side depends only on $M_0$ and is independent of $z \neq 0$. Since $r \ge 3 > 2$, we obtain $M_1 = M_2 \neq \emptyset$, contradicting pairwise disjointness. (When permuting to $p = 2$ in part~(3), there is only one $x \neq 0$, yielding precisely the $2$-box checkerboard $M_0 = Y_0 \times Z_0$, $M_1 = Y_0^c \times Z_0^c$.)

Thus $\alpha = 0$, so every nonempty $M_z$ satisfies $M_z(\zeta_p, \zeta_q) = 0$ and by two-prime $0$--$1$ Lam--Leung is a union of full $p$-lines or full $q$-lines. If $M$ contained both a $p$-line in $M_{z_1}$ and a $q$-line in $M_{z_2}$, then $z_1 = z_2$ violates disjointness of the two lines, while $z_1 \neq z_2$ contradicts pairwise disjointness of $M_{z_1}, M_{z_2}$. Likewise, distinct $p$-lines in $M$ must have distinct $y$-coordinates (so $k_p \le q$), and distinct $q$-lines must have distinct $x$-coordinates (so $k_q \le p$).
\end{proof}

\section{Odd-prime coordinate removal and common
complements}\label{odd-prime-coordinate-removal-and-common-complements}

\subsection{1. Removing an odd prime power not dividing the
cardinality}\label{removing-an-odd-prime-power-not-dividing-the-cardinality}

\textbf{Proposition.} Let \(n\) and \(p\) be coprime, with \(p\) an odd
prime, and let \((A,\Lambda)\) be an \(m\)-point spectral pair in
\(\mathbb Z_n\times\mathbb Z_{p^a}\), \(a\ge1\). If \(p\nmid m\), then
projection to \(\mathbb Z_n\) is injective on both sets, and the
projections form a spectral pair.

\textbf{Proof.} This extends
\href{https://arxiv.org/abs/2610.02218}{Tan--Zhang, Theorem 2.3}. Write
the unnormalized character matrix as \[
F_{(x,i),(\lambda,j)}=\zeta_n^{x\lambda}\zeta_{p^a}^{ij},\qquad F^*F=FF^*=mI.
\] Let \(W\) omit the \(p^a\)-phase. Write \(j=g+p^{a-1}k\) with
\(0\le g<p^{a-1}\) and \(0\le k<p\), and put
\(Q_{g,k}=W_{g,k}W^*_{g,k}\), using the columns with that exact \(j\).
Those columns' Gram matrix is unchanged by removing their common row
phase, so \(Q_{g,k}\) is positive semidefinite, satisfies
\(Q_{g,k}^2=mQ_{g,k}\), and has entries in \(R=\mathbb Z[\zeta_n]\).

Partition rows by \(i\bmod p\). For different row blocks \(i-i'\) is a
unit modulo \(p^a\). Orthogonality, together with the minimal polynomial
\(\Phi_{p^a}(X)=\sum_{k=0}^{p-1}X^{kp^{a-1}}\) over
\(\mathbb Q(\zeta_n)\), shows that the \((i,i')\)-off-block entries of
the \(Q_{g,k}\) are constant in \(k\) for each fixed \(g\). Indeed, a
polynomial of degree at most \(p^a-1\) divisible by \(\Phi_{p^a}\) has
equal coefficients at \(g+p^{a-1}k\). Write \(Q_{g,k}=D_{g,k}+B_g\),
with \(D_{g,k}\) block diagonal and \(B_g\) off-block.

For fixed \(g\), the corresponding original columns are mutually
orthogonal, so their row Gram is an \(m\)-scaled projection. Undo the
common phase \(\zeta_{p^a}^{ig}\) on each row. The remaining
\(\zeta_p^{ik}\) phases are constant within row blocks and cancel the
common off-block entries upon summing over \(k\). Thus
\(S_g=\sum_kD_{g,k}\) is an \(m\)-scaled projection. If \(v\) is in a
single block of \(\ker S_g\), then \(v^*Q_{g,k}v=v^*D_{g,k}v=0\) since
the diagonal blocks are positive semidefinite and sum to \(S_g\).
Positivity gives \(Q_{g,k}v=0\), hence \(B_gv=0\). Such vectors span
\(\ker S_g\); self-adjointness yields \(S_gB_g=B_gS_g=mB_g\). Taking
off-diagonal blocks in \(\sum_kQ_{g,k}^2=m\sum_kQ_{g,k}\) now gives \[
p(B_g^2)_{uv}=m(p-2)(B_g)_{uv}\quad(u\ne v).
\] Because \(m(p-2)\) is prime to \(p\), induction puts every entry of
\(B_g\) in \(p^tR\) for every \(t\): the step from \(p^t\) is through
\(p^{2t+1}\). Therefore \(B_g=0\), since \(R\) is free of finite rank
over \(\mathbb Z\).

For \(a=1\) this gives \(WW^*=mI\). Otherwise, replace the row
coordinate \(i\) by \(\lfloor i/p\rfloor\) and the column coordinate
\(j\) by \(g=j\bmod p^{a-1}\), with phases now at modulus \(p^{a-1}\).
Row inner products between different original blocks vanish because all
\(Q_{g,k}\) are block diagonal. Inside one original block they agree
with the original matrix, because
\(i-i'=p(\lfloor i/p\rfloor-\lfloor i'/p\rfloor)\). The resulting matrix
has row Gram \(mI\), so its row and column points are distinct and form
a new spectral pair. Induction completes the proof; the final map is the
usual projection to \(\mathbb Z_n\).

In both manuscripts this eliminates every missing-odd-prime cardinality:
the image tiles the residual one- or two-prime group by the known
results, including \href{https://arxiv.org/abs/2005.05800}{Malikiosis,
Corollary 11.6}, and the full inverse image of a complement tiles the
original graph. This does not eliminate a missing even factor or deal
with cardinalities divisible by all three primes.

\subsection{\texorpdfstring{2. All common-spectrum tiles in
\(\mathbb Z_{p^2q^2}\) have a common
complement}{2. All common-spectrum tiles in \textbackslash mathbb Z\_\{p\^{}2q\^{}2\} have a common complement}}\label{all-common-spectrum-tiles-in-mathbb-z_p2q2-have-a-common-complement}

\textbf{Proposition.} If \(X,Y\subseteq \mathbb Z_{p^2q^2}\), \(p<q\),
tile and have a common spectrum \(\Gamma\), their pure prime-power
Fourier zeros coincide. Hence they share the standard Coven--Meyerowitz
complement.

\textbf{Proof.} Put \(m=|X|=|Y|=|\Gamma|\), which divides \(p^2q^2\).
(T1) gives precisely \(v_\ell(m)\) pure zero orders at each prime
\(\ell\), so only valuation \(1\) requires identifying the order. By
\href{https://arxiv.org/abs/math/9511209}{Lam--Leung's two-prime
theorem}, a projected multiset vanishing at order \(p^i q^j\) decomposes
into full prime cycles. A \(p\)-cycle projects to a full \(p\)-cycle at
\(p^i\), and similarly for \(q\).

\begin{itemize}
\tightlist
\item
  If \(m=p\) or \(q\), a nonzero \(\Gamma\)-difference determines the
  pure prime power in both masks: at a mixed character order, the
  equality \(ap+bq=m\) forces the entire vanishing sum to be the cycle
  for the prime dividing \(m\).
\item
  If \(m=pq^2\) or \(p^2q\), project \(\Gamma\) onto the saturated
  prime-power coordinate. Pigeonhole gives a nonzero pure difference in
  the unsaturated coordinate, fixing its zero order for both tiles.
\item
  If \(m=pq\), then \(pq>p^2\), so a pure \(q\)-difference fixes the
  same order \(q^{j_0}\) for both. If the \(p\)-power signatures
  differed, there would be no pure \(p\)-difference in \(\Gamma\). For a
  mixed \(\Gamma\)-difference, \(pq=ap+bq\) implies \(q\mid a\) and
  \(p\mid b\). Thus the vanishing sum in each tile is made entirely of
  one prime's cycles. The \(p\)-power in the mixed order cannot be a
  zero of both tiles; therefore at least one sum uses \(q\)-cycles, so
  the \(q\)-part of the order must be \(q^{j_0}\). This applies to every
  nonzero difference of \(\Gamma\). If \(j_0=1\), the \(q\)-coordinates
  are distinct in a single mod-\(q\) class; if \(j_0=2\), they are
  distinct mod \(q\). Either bounds \(|\Gamma|\le q\), contradiction.
\end{itemize}

All remaining \(m\) have no unsaturated nonzero valuation. (T2) holds
for tiles in two-prime groups, so the standard tiling complement depends
only on the common prime-power signature, as required. The same
conclusion holds with only one or neither exponent squared; the
nontrivial signature cases are a subset of the ones proved here.

\section{Order-independent reductions for the small Fuglede
manuscript}\label{order-independent-reductions-for-the-small-fuglede-manuscript}

Notation: \(P,Q,R\) are distinct primes, no relative size assumed,
\(N=P^2Q^2R\),
\(G=\mathbb Z_{P^2}\times\mathbb Z_{Q^2}\times\mathbb Z_R\). Let
\((A,B)\) be a spectral pair of nonempty subsets, \(m=|A|=|B|\), and
\(S[d]=0\) mean vanishing at all Fourier characters of exact order
\(d\). Orthogonality is symmetric: an exact-order \(d\) difference in
one set forces vanishing at \(d\) in the other. \(S[\ell]=0\) for a
prime \(\ell\) is uniformity modulo \(\ell\). Also if \(S[\ell]\) and
\(S[\ell^2]\) both vanish, \(\ell^2\mid |S|\), by the product of their
distinct cyclotomic factors evaluated at 1. If \(\ell\nmid |S|\),
neither can vanish. \textbf{No converse asserting
\(\ell^2\nmid |S|\Rightarrow S[\ell^2]\ne0\) is used.}

\subsection{1. Known reductions, with lifting
directions}\label{known-reductions-with-lifting-directions}

The spectral-to-tiling direction in every proper cyclic
subgroup/quotient of \(G\) follows from the results for \(P^2QR\)
(Somlai~\cite{SomlaiP2QR}), two-prime orders dividing \(P^2Q^2\)
(Kiss--Malikiosis--Somlai--Vizer~\cite[Theorems 2.5--2.6]{KMSVDiscrete};
see also Malikiosis~\cite[Theorem 1.4]{MalikiosisCyclic}), and their
divisor cases. These references concern cyclic groups. If
one member is contained in a coset of a proper subgroup \(H\), translate
it into \(H\). The other member projects injectively to \(\widehat H\):
equal restricted characters would give identical rows or columns in the
square spectral matrix. The pair is spectral in that smaller group. Both
members tile the large group: the coset-contained member uses a tiling
complement in \(H\) plus representatives of \(G/H\); the projected
member lifts tiling by taking the full preimage of the projected
complement, since that member projects injectively.

If a member, say \(B\), is periodic by a nontrivial group \(H\), replace
\(H\) by a prime-order subgroup of it, and write \(B\) as the full
inverse image of \(B'\) in \(G/H\). The classes of \(A\) by restriction
of their characters to \(H\), translated to \(H^\perp\), are orthogonal
on \(B'\) and each has at most \(|B'|\) points. Their total cardinality
saturates the bound, so every translated class has spectrum \(B'\). The
quotient is one of \(P^2Q^2,\ PQ^2R,\ P^2QR\); every spectral subset of
it tiles by the cited smaller-group theorems.

For lifting the tiling of \(A\) we need a \textbf{common} complement of
those classes. Write \(M\) for the quotient order and \(s\) for their
size. In the two-square, two-prime case this is proved in the preceding
two-square common-complement argument. For the quotient \(\ell^2tu\)
with three distinct primes, if an odd prime does not divide \(s\), the
accompanying projection theorem removes it from every class and the
common spectrum. In the resulting two-prime group \(p^2q\) or \(pq\),
write \(p\) for the possibly squared prime. Only the \(p\)-signature can be
ambiguous, when the common cardinality is \(p\) or \(pq\). At size \(pq\),
projection of the spectrum onto its \(q\)-coordinate forces a pure
\(p\)-power difference. At size \(p\), any nonzero spectrum difference fixes the
\(p\)-signature: the two-prime cycle decomposition of its vanishing mask
can use only one \(p\)-cycle when the total weight is \(p\) (since
\(ap+bq=p\) with nonnegative integers \(a,b\)); the \(p\)-power part of that difference
therefore gives the same zero order in every class. Therefore the canonical complement is common in these
smaller groups. Lift by the full inverse image of the complement.
Otherwise every odd prime divides \(s\). The cases with \(M/s\) a prime
power have a common complement by the construction of
\href{https://arxiv.org/pdf/2308.16277}{Fallon et al., Proposition 4.2}:
the complement is determined by the pure prime-power zeros of the fixed
spectrum \(B'\). The case \(M=s\) is trivial. The only other possibility
is that \(M=2\ell^2t\), \(\ell,t\) odd, with \(s=\ell t\). The spectrum
\(B'\) projects onto a set of at most \(2t<\ell t\) points after
dropping the \(\ell\)-coordinate. Thus it has a pure \(\ell\)-power
difference. That order vanishes for every spatial class, fixing the only
ambiguous prime-power zero by (T1). They have a common canonical (T2)
complement. This proves tiling of \(A\) class by class using one subset
of \(H^\perp\) as the translation set. The periodic \(B\) itself tiles
by lifting the tiling of \(B'\).

\subsection{2. Both top frequencies nonzero: a genuinely order-free
partial
theorem}\label{both-top-frequencies-nonzero-a-genuinely-order-free-partial-theorem}

\textbf{Theorem.} If \(A[N]\ne0\) and \(B[N]\ne0\), both members tile
\(G\).

First suppose neither member lies in a proper prime coset. Its
projection to \(\mathbb Z_P\times\mathbb Z_Q\times\mathbb Z_R\) is a
pairwise-intersecting family: two projected points share at least one
coordinate, because otherwise their difference has order \(N\). Such a
family not contained in a coordinate plane either lies in the three
coordinate lines through one center, with every arm nonempty outside its
center, or in a four-vertex parity tetrahedron. Proof: choose two points
agreeing in exactly one coordinate (otherwise a family with pairwise
agreements in at least two coordinates lies in a line). Label them
\((0,0,0),(0,1,1)\). A point with nonzero first coordinate must have its
last coordinates \((0,1)\) or \((1,0)\). If both patterns occur their
first coordinates must agree, and pairwise intersection with these four
vertices forces the tetrahedron. If only \((0,1)\) occurs, any remaining
point with first coordinate zero must have second coordinate 0 or third
coordinate 1; this gives the three-line cross centered at \((0,0,1)\).
Noncontainment in coordinate planes supplies all three arms.

Likewise a set whose \((P,Q)\)-projection is in neither a row nor a
column has two projected points differing in both coordinates. Since
these lifts cannot differ in all three coordinates, the two lifts have
difference of order \(P^2 Q^2\). Hence \(A[P^2Q^2]=B[P^2Q^2]=0\).
To see the local consequence directly, let \(H_P,H_Q,H_R\) be the
subgroups of orders \(P,Q,R\), and put
\[
  F_A(x)=\sum_{w\in H_R}\mathbf 1_A(x+w).
\]
The Fourier support of \(F_A\) is trivial on \(H_R\). A frequency
nontrivial on both \(H_P\) and \(H_Q\) in this support would have exact
order \(P^2Q^2\), which is a zero of \(A\). For \(s\in H_P\),
\(t\in H_Q\), the mixed difference in these two directions multiplies a
Fourier coefficient by \((\chi(s)-1)(\chi(t)-1)\), and thus vanishes.
In a low \((P,Q)\) pair with unique occupied \(R\) coordinate, the
marginal equals \(\mathbf 1_A\) at that \(R\) coordinate. Its binary
matrix in the two high digits therefore satisfies the rectangle identity.
A binary additive rectangle depends on at most one coordinate: in a
nonnegative row-plus-column decomposition, positive terms from both
directions would sum to at least two. In particular, any occupied such
fiber contains a full \(P\)- or \(Q\)-line. The same applies to \(B\).
Such a residue
pair exists in both shapes (every non-center \(P\) or \(Q\) arm fiber,
or every tetrahedron vertex). So each member has at least one of its low
\(P,Q\) orders zero. It cannot have both: a tetrahedron uses at most two
residues along either direction, and at least one of \(P,Q\) exceeds 2.
In a cross, uniformity of both orders would place the proportions
\(1-1/P\) and \(1-1/Q\) of the whole set on two disjoint non-center
arms, whose sum exceeds 1.

A tetrahedron can be ruled out directly. Each of its occupied low
\((P,Q)\) pairs has a unique \(R\) level, so the binary rectangle
argument applies at every occupied point. The other member has exactly
one squared-prime low zero, in direction \(s\in\{P,Q\}\). The other
direction is forbidden by spectral orthogonality: two points differing
by a nonzero element of its prime-order subgroup would force a zero at
that prime. Consequently the full \(s\)-line through every occupied
point belongs to the tetrahedron set. It is therefore invariant under
translation by any nonzero \(u\in H_s\). At a primitive character
\(\chi\), translation multiplies its Fourier coefficient by
\(\chi(u)\ne1\), since a primitive character is faithful. This forces its
top coefficient to vanish, contrary to the assumption.

For a cross, say \(A\), choose \(\ell\in\{P,Q\}\) with \(A[\ell]=0\),
and let \(s\in\{P,Q\}\) be the unique squared-prime low zero of \(B\).
Every non-center \(\ell\)-arm fiber is a primitive \(PQ\) vanishing mask
with unique \(R\) coordinate. It consists of exactly one \(s\)-line:
opposite-direction lines are forbidden by \(B\), and two parallel
\(s\)-lines would create an opposite-direction difference. Thus every
mod-\(\ell\) slice has size \(s\) by equidistribution. The other
squared-prime arm is nonempty; its unique-\(R\) fiber in the central
mod-\(\ell\) slice is also a single \(s\)-line. It fills that central
slice. But the \(R\) arm would have to lie in that slice and cannot
belong to the other arm. Contradiction. This argument replaces the
previous separate prime-power-cardinality assertion for equal low-zero
primes.

Finally if a member lies in a proper prime coset, use the injective
quotient lifting in Section~\ref{known-reductions-with-lifting-directions}, which proves tiling of both members and
does not require common complements.

\subsection{3. Trace lemma used below}\label{trace-lemma-used-below}

For a spectral pair of size \(m\), let \(B=B_P\sqcup B_Q\), the first
part periodic along the order-\(P\) direction and the second periodic
along the order-\(Q\) direction. On \(\ell^2(A)\), let \(E\) project
onto the normalized characters from \(B_P\); its diagonal is constantly
\(|B_P|/m\). The range of \(E\) is invariant under multiplication by the
phase of the low \(P\)-coordinate, since this multiplication permutes
its basis. The range of \(I-E\) is invariant under the corresponding
\(Q\)-phase. Both operators are unitary with finite order, so \(E\)
commutes with the projections onto the mod-\(P\) and mod-\(Q\) slices,
and onto their intersections. Thus the trace on each modular cell is the
integer \(|B_P|\,|A_{u,v}|/m\).

If both line types are nonempty, their pure-order differences force
\(A[P]=A[Q]=0\); hence each \(Q\)-slice of \(A\) has size \(m/Q\) and
the trace on it gives \(Q\mid |B_P|\). Periodicity itself gives
\(P\mid |B_P|\). Interchanging primes gives \(PQ\mid |B_Q|\) as well.

\subsection{4. Reverse direction}\label{reverse-direction}

The construction in Section~\ref{sec:case-roadmap} applies
directly at period \(N\). There is no need to lift a tile to a larger
period and then descend its spectrum.

\subsection{5. Squarefree prime R=2, odd cardinality: no
nondivisors}\label{squarefree-prime-r2-odd-cardinality-no-nondivisors}

Assume \(R=2\) and m odd. Use Section 2 or swap to take \(B[N]=0\). Both
members have nonzero order-2 coefficient and project injectively onto
\(\mathbb Z_{P^2}\times\mathbb Z_{Q^2}\). In a mod-\((P,Q)\) fiber,
avoidance of order 2 and top vanishing give the disjoint-slice
classification: pure P-lines, pure Q-lines, or one checkerboard. In fact
\textbf{no checkerboard is possible at any size}. Suppose there were a
checkerboard \(X\times Y\) at z=0 and \(X^c\times Y^c\) at z=1, for
nonempty proper X,Y. Its local primitive \(PQ\) coefficient ignoring z
is \[
2\left(\sum_{i\in X}\zeta_P^i\right)\left(\sum_{j\in Y}\zeta_Q^j\right)\ne0.
\] A proper nonempty subset cannot vanish at a primitive prime root, and
separation of the mod-\((P,Q)\) coefficients gives \(B[P^2Q^2]\ne0\).
Also the complementary sides supply pure-order P and Q differences as
both primes are odd, so \(A[P]=A[Q]=0\). Each z slice of A avoids order
\(P^2Q^2\) and its projection mod \((P,Q)\) is contained in one row or
one column. Thus each slice has at most \(m/\min(P,Q)\) points by the
full modular marginal. Summing the two slices gives
\(m\le2m/\min(P,Q)<m\).

Write \(B=B_P\sqcup B_Q\) according to its pure lines. If only one type
is present, the periodic member has a spectral quotient of known
modulus, so \(m\mid N\) (this divisibility conclusion needs no common
tiling complement). If both are present, \(A[P]=A[Q]=0\). The trace
argument of Section 3 gives \(PQ\mid|B_P|,|B_Q|\). Thus \(m=kPQ\), and
assume \(P<Q\) by interchanging the squared primes. If \(P^2\mid m\) but
\(Q^2\nmid m\), then \(A[Q^2]\ne0\) so the usual \(h_Q\) certificate
gives \(m\le2P^2Q\). As \(m\) is odd this forces \(m=P^2Q\). In the
symmetric case \(m=PQ^2\); if both squares divide then injectivity gives
\(m=P^2Q^2\).

Otherwise \(k\) is coprime to \(PQ\); for a nondivisor, \(k\ge3\). Here
\(A[P^2],A[Q^2]\ne0\) from their low zeros and valuations 1. Thus
\(h_Q\) gives \(k\le2P\), and \(A[P^2Q^2]=0\): otherwise fixing the high
P digit, high Q digit and z gives \(2PQ\) blocks of B, each containing
at most one point. Any pair in a block would have order \(P^2,Q^2\), or
\(P^2Q^2\). This elementary block bound contradicts \(m=kPQ>2PQ\). By
injectivity the projected mod-\((P,Q)\) fibers of A are 0--1, so the
two-prime Lam--Leung decomposition makes each fiber size a multiple of P
or a multiple of Q. Write \(|B_P|=cPQ\) with \(0<c<k\), \(g=\gcd(k,c)\),
\(d=k/g\). The projector onto the characters indexed by \(B_P\) commutes
with both modular slice projectors (it is invariant under order-P
multiplication, while its orthogonal complement is invariant under
order-Q multiplication), hence with their product onto each
mod-\((P,Q)\) fiber. The trace of its restriction there is
\(|A_{u,w}|c/k\), an integer. Thus every \(|A_{u,w}|\) is a multiple of
d.~As \(\gcd(d,PQ)=1\), divide the modular count matrix by d to obtain
an integer matrix whose entries are still of one of the two types:
multiples of P or multiples of Q. Its column sums are \(gP\), and its
row sums are \(gQ\). In each column, the sum of the Q-type entries is
divisible by P and by Q, hence by PQ. But \(g\le k/2\le P<Q\) (g is a
proper divisor of k), so each column sum \(gP<PQ\), making every Q-type
entry zero. Now every row sum \(gQ\) must be divisible by P, impossible
because \(P\nmid gQ\). This rules out every odd nondivisor when the
single prime R is 2. No numeric LP certificates are used.

\subsection{6. Squarefree prime R=2: every case with a nonzero top mode
reduces to a proper
coset}\label{squarefree-prime-r2-every-case-with-a-nonzero-top-mode-reduces-to-a-proper-coset}

\textbf{Lemma.} For \(R=2\), if \(A[N]\ne0\), then \(B\) lies in a
proper prime coset.

Suppose not. Since B lies in neither a mod-P nor a mod-Q coset, two of
its points differ in both corresponding low residues, and they must have
the same parity (else their difference has order N). This gives
\(A[P^2Q^2]=0\). Its projection into the two odd factors may now be a
\textbf{multiset}, but the nonnegative two-prime cycle theorem still
applies within each mod-\((P,Q)\) cell, by cyclotomic basis separation.
In particular each positive projected entry is on a full P- or Q-line
appearing in the decomposition.

Suppose one such projected line of length \(s\in\{P,Q\}\) permits actual
representatives with two different parities. Since \(s\ge3\) is odd, it
also has a pair of representatives of equal parity. This gives
differences of both orders \(s,2s\) in A; hence \(B[s]=B[2s]=0\). By
adding and subtracting the two root evaluations, each B parity slice is
equidistributed mod s. Both slices are nonempty by the assumption on
proper cosets, so they each use all s residues. Between the two parity
slices, \(A[N]\ne0\) prevents a pair differing in both odd-prime low
residues. If one slice has two points with different other-prime
residues, then: - if their s residues agree, all points in the other
slice must have that s residue; - if their s residues differ, all points
in the other slice must use one of those two s residues. Both contradict
surjectivity to at least three s residues. Thus each parity slice has
just one other-prime residue, and these residues must agree, again by
cross-slice compatibility and surjectivity mod s. This is a proper
coset, a contradiction.

Therefore every projected line has constant parity with a unique lift at
each point. In particular a projected point of multiplicity 2 is
impossible: it occurs in some full line and either parity can be chosen
at that point, allowing alternation with a representative at another
point of the line. Hence A is covered by actual P- and Q-lines. Each
projected line in the decomposition lifts as a full line; since all
projected multiplicities are now 1, the decomposition is into disjoint
lines. Every line vanishes at N, making \(A[N]=0\), again a
contradiction. This proves the lemma and is symmetric in A and B.

\subsection{7. Squarefree prime R=2: completion of the odd-cardinality
divisors, and additional even
branches}\label{squarefree-prime-r2-completion-of-the-odd-cardinality-divisors-and-additional-even-branches}

Use Section 6 or take both top modes zero. By Section 5 no odd
nondivisor is possible. Both members have the pure line splits from
Section 5; if either split is pure globally, use the
quotient-and-common-complement argument. For \(m=PQ\) the two positive
multiples of PQ cannot sum to PQ, and \(m=P^2Q^2\) tiles as a full
transversal by injectivity.

For \(m=s^2t\), \(\{s,t\}=\{P,Q\}\), if both splits are mixed, then the
rank-trace condition of Section 5 forces every modular cell of either
member to have cardinality divisible by s, because \(m/(st)=s\) is
prime. Thus any t-line-type cell is a full projected \(P\times Q\) cell:
its number of t-lines is a positive multiple of s and at most s, by
disjointness of the projected P/Q grid classes. Pick three projected
points in a full t-type cell of B with pairwise distinct high P digits
and pairwise distinct high Q digits. Two have the same parity, giving a
difference of order \(PQ\). Consequently \(A[PQ]=0\), and A also has
both low prime zeros from mixedness of B. Its modular count matrix is
therefore uniform, with value \(s\) in every cell. A itself has a t-type
full cell with cardinality \(st>s\), contradiction.

For balanced \(m=2PQ\) \textbf{when \(A[2],B[2]\ne0\)}, both top modes
may be taken zero by Section 6. Again the pure-slice classification
applies to both, and checkerboards are forbidden by the Section 5
argument (which did not use oddness except for obtaining
\(A[2],B[2]\ne0\)). If both are mixed, their two type masses are PQ
each. Rank trace forces every cell of B to be even, as \(|A_P|/m=1/2\).
Summing over the cells of either B-type gives PQ even, contradiction. A
purely periodic case reduces to known smaller groups.

For even nondivisors \(m=2kPQ\) \textbf{when \(A[2],B[2]\ne0\)}, the
Section 5 argument also applies. For any exponent-2 valuation at P or Q
the single-coordinate bound already forces divisor cardinality
(e.g.~\(P^2\mid m\), \(Q^2\nmid m\), \(m\le2P^2Q\), hence equality). In
the remaining nondivisor case \(2\le k<P<Q\), because \(m\le2P^2Q\) and
\(P^2\nmid m\). The trace denominator is now \(d=2k/g\) where
\(g=\gcd(2k,c)\) and \(cPQ=|B_P|\); \(g\) is a proper divisor of \(2k\),
so \(g\le k<P<Q\). Since \(\gcd(2k,PQ)=1\), the same scaled-column
argument gives the contradiction. Injection to the odd core follows here
from the hypotheses \(A[2],B[2]\ne0\), not from odd cardinality.

This leaves even cardinality where a low order-2 coefficient vanishes,
and general balanced odd-prime cases, outside these new arguments.

\section{The nonzero low singleton mode in Z\_(P² Q²
R)}\label{the-nonzero-low-singleton-mode-in-z_puxb2-quxb2-r}

Throughout, \(P,Q\) are odd distinct primes and \(R\) is any other
prime. Let \(G=\mathbb Z_{P^2}\times\mathbb Z_{Q^2}\times\mathbb Z_R\),
\(N=|G|\), and let \((A,B)\) be a nonempty spectral pair of size \(m\).
Write \(A[d]\) for its evaluation at characters of exact order \(d\). We
use the established small-group and common-complement reductions in the
last supplement: if either member is periodic by a prime-order subgroup,
both tile \(G\), and in particular their cardinality divides \(N\). If
\(R=2\) and either top mode is nonzero, both tile by the preceding
supplement's proper-coset reduction.

\textbf{Proposition.} Suppose that \(A[N]=B[N]=0\), and at least one of
\(A[R],B[R]\) is nonzero. 1. If \(m=PQR\), both members tile, without
any ordering restriction on \(P,Q,R\). 2. If \(R=2\), then both members
tile for every \(m\). In particular, this removes the prior requirement
that both order-2 coefficients be nonzero.

By swapping choose \(A[R]\ne0\). For each modular cell
\((u,v)=(x\bmod P,y\bmod Q)\) of \(B\), the primitive \(PQ\) eval of its
\(z\)-slices is constant by \(B[N]=0\) and cyclotomic separation. These
slices are pairwise disjoint in projection to the high-digit grid since
\(A[R]\ne0\). If \(R\ge3\), the manuscript's disjoint-slice lemma forces
pure \(P\)- or pure \(Q\)-lines in each cell. For \(R=2\), the only
exceptional shape is a complementary two-box checkerboard. Its primitive
\(PQ\) coefficient after summing the two slices is
\(2\sum_{x\in X}\zeta_P^x\sum_{y\in Y}\zeta_Q^y\ne0\), so
\(B[P^2Q^2]\ne0\). Within that checkerboard both pure orders \(P,Q\)
occur as differences because \(P,Q\ge3\), giving \(A[P]=A[Q]=0\). Each
parity slice of \(A\) avoids order \(P^2Q^2\), hence projects to a
single row or column mod \((P,Q)\) and has size at most \(m/\min(P,Q)\).
This contradicts \(m>2m/\min(P,Q)\), without assuming \(B[2]\ne0\).

Thus \(B=B_P\sqcup B_Q\) by line types, assigned per modular cell. If
only one type is nonempty, the periodic reduction applies. Otherwise
both \(A[P],A[Q]=0\); the trace lemma gives \(PQ\mid |B_P|,|B_Q|\). We
use that trace lemma also in the reverse orientation: when
\(A=A_P\sqcup A_Q\), the projection onto the \(A_P\) characters in
\(\ell^2(B)\) commutes with the mod-\(P\) and mod-\(Q\) slice
projections (the complementary projection commutes with the \(Q\)
phase). Its diagonal is \(|A_P|/m\). In particular \[
 \frac{|A_P|\,|B_{uv}|}{m}\in\mathbb Z. \tag{1}
\]

\subsubsection{\texorpdfstring{Case \(m=PQR\),
\(A[P^2Q^2]\ne0\)}{Case m=PQR, A{[}P\^{}2Q\^{}2{]}\textbackslash ne0}}\label{case-mpqr-ap2q2ne0}

The low zeros of \(A\) and \(v_P(m)=v_Q(m)=1\) imply
\(A[P^2],A[Q^2]\ne0\). So \(B\) avoids orders \(P^2,Q^2,P^2Q^2\) on
differences. Partition \(B\) by the two high-digit coordinates
\(\lfloor x/P\rfloor,\lfloor y/Q\rfloor\) and \(z\). Each of the \(PQR\)
blocks has at most one point, since two distinct points in one block
would give one of those three orders. Equality in cardinality fills
every block. Within one \(z\)-layer a \(P\)-line occupies all high \(P\)
digits at one high \(Q\) digit; a \(Q\)-line similarly occupies all high
\(Q\) digits at one high \(P\) digit. They intersect in high-digit
indices, so cannot coexist at that layer. Mixedness therefore gives at
least one whole layer consisting of \(P\)-lines and one of \(Q\)-lines.

Now \(f=(1+u_P)(1+u_Q)\) is nonnegative, has mean one and Fourier
support in \(\{1,P^2,Q^2,P^2Q^2\}\) (notations as in the manuscript).
For \(w=|\widehat{\mathbf1_B}|^2/m^2\) the spectral support condition
gives \(\langle f,w\rangle=N/m=PQ=f(0)w(0)\). Consequently \(w\)
vanishes wherever \(f\) is positive off zero. In particular
\(B[RP^2]=B[RQ^2]=0\): for either order the relevant coordinate of exact
order \(P^2\) or \(Q^2\) contributes \(1\), and the other coordinate is
zero. Cyclotomic independence at the singleton prime \(R\) therefore
makes the \(P^2\) eval of every \(B_z\) equal, and similarly for
\(Q^2\). One \(P\)-line layer has \(P^2\) eval zero; one \(Q\)-line
layer has \(Q^2\) eval zero. Summing gives \(B[P^2]=B[Q^2]=0\). Since
\(P^2,Q^2\nmid m\), both \(B[P],B[Q]\ne0\).

Use \(A[N]=0\) and the disjoint-slice lemma in the \(P\) direction
(length \(P\ge3\)), since order \(P\) is avoided in \(A\). Each cell is
either a union of complete \(Q\)-lines or complete \(R\)-lines. The
\(Q\)-lines are forbidden by \(B[Q]\ne0\), so \(A\) is \(R\)-periodic,
contradicting \(A[R]\ne0\).

\subsubsection{\texorpdfstring{Case
\(A[P^2Q^2]=0\)}{Case A{[}P\^{}2Q\^{}2{]}=0}}\label{case-ap2q20}

This applies both in the remaining balanced case and when \(m=kPQR\),
\(2\le k<\min(P,Q)\): the same high-digit packing bound forces
\(A[P^2Q^2]=0\) at these larger sizes. Since \(A[N]=0\), the local
primitive \(PQ\) evals of its \(z\)-slices are constant per cell; their
sum is zero by \(A[P^2Q^2]=0\), hence each vanishes individually.
Two-prime Lam--Leung gives, in each slice, a disjoint union of \(P\)- or
\(Q\)-lines. Therefore \(A=A_P\sqcup A_Q\). If pure, the periodic
reduction applies. Otherwise \(B[P]=B[Q]=0\), and both masses of \(A\)
are positive multiples of \(PQ\).

Suppose \(m=kPQR\) with \(\gcd(k,PQ)=1\), including \(k=1\). Write
\(|A_P|=cPQ\) with \(0<c<kR\), \(g=\gcd(c,kR)\), and \(d=kR/g\). By (1),
\(d\mid |B_{uv}|\) for all \(u,v\). Every cell of \(B\) is a single line
type, so after division by \(d\) every entry is still a multiple of
\(P\) or \(Q\), since \(\gcd(d,PQ)=1\). The column sums (indexed by mod
\(Q\)) equal \(gP\), and the row sums \(gQ\). If \(g<Q\), then in each
column the total of the \(Q\)-type entries is divisible by \(PQ\) and
less than \(PQ\), so is zero. This would force \(P\mid gQ\), impossible
since \(g\mid kR\). For \(k=1\), \(g=1\) because \(R\) is prime. For
\(R=2\), \(g\le k<\min(P,Q)\), so again \(g<Q\).

To exhaust all \(m\) when \(R=2\), the mixed \(B\) case already gave
\(PQ\mid m\). Odd \(m\) was proved in the prior supplement. For even
\(m\), the size bound \(m\le N/\ell^{2-\min(2,v_\ell(m))}\), for
\(\ell=P,Q\), handles every case except \(m=2kPQ\) with
\(1\le k<\min(P,Q)\): whenever one of \(P^2,Q^2\) also divides \(m\),
the remaining coindex is a prime power or \(1\), and the general
prime-power-coindex criterion applies. Thus the displayed argument
covers all even sizes with at least one low mode nonzero, and swapping
is legitimate since a contradiction or a bilateral periodic/proper-coset
conclusion was used throughout.

\subsubsection{\texorpdfstring{Additional nonzero-top branch, for
\(R\ge3\)}{Additional nonzero-top branch, for R\textbackslash ge3}}\label{additional-nonzero-top-branch-for-rge3}

Suppose \(A[N]\ne0,\ B[N]=0,\ A[R]\ne0\). Then \(B\) still has the
pure-cell decomposition above. If it lies in a proper coset or is
globally periodic, both members tile. Otherwise the low-residue
projection of \(B\) is a proper-plane-free pairwise-intersecting family.
By the cross/tetrahedron lemma from the last supplement, it lies in a
three-axis cross or parity tetrahedron. Since its projection ignoring
\(z\) is injective, each low \((P,Q)\) cell has total at most \(PQ\),
even across all \(z\)'s.

For \(m=kPQR\), \(k\ge1\), we must have \(B[R]\ne0\). If \(B[R]=0\),
every \(z\)-slice has mass \(kPQ\). In the cross, off the center \(z\)
all such slices lie in the same low \((P,Q)\) cell, and \(R-1\ge2\),
contradicting its total cap \(PQ\). In the tetrahedron at most two
\(z\)'s occur, also a contradiction. Hence \(A\) also projects
injectively ignoring \(z\).

If \(k=1\) and \(A[P^2Q^2]\ne0\), the high-digit packing equality used
above gives exactly \(PQ\) points in every \(z\)-slice of \(B\), already
contradicted by the same geometry. If \(k>1\), high-digit packing forces
\(A[P^2Q^2]=0\) outright. Thus in either case we may assume
\(A[P^2Q^2]=0\). Its projected modular cells, as \(0\)-\(1\) vanishing
masks at primitive \(PQ\), are pure lines. We do not claim these
projected lines lift to actual lines. Use the trace of the
\textbf{actual} \(B\) line projection on \(\ell^2(A)\) to get
\(d\mid |A_{uv}|\), where \(d=kR/g,\ g=\gcd(c,kR)\), \(|B_P|=cPQ\),
\(0<c<kR\). Crucially: - the cross has at most \(P+Q-1\) distinct low
\((P,Q)\) cells and the tetrahedron at most four; - thus
\(kR\le P+Q-1\), and taking \(P<Q\) gives \(g\le kR/2<Q\).

When \(\gcd(k,PQ)=1\), the scaled-marginal argument applies to \(A\):
its low zeros follow from the actual mixed \(B\), and its pure modular
cell counts follow from projected Lam--Leung, not from an assumed lift
of lines. It gives \(P\mid gQ\), impossible. This closes the balanced
and nondivisor cases in this orientation (and, by swapping, the
corresponding cases with \(B[N]\ne0,\ B[R]\ne0\)).

\subsubsection{\texorpdfstring{Another balanced subcase at \(R=2\) with
both low singleton modes
zero}{Another balanced subcase at R=2 with both low singleton modes zero}}\label{another-balanced-subcase-at-r2-with-both-low-singleton-modes-zero}

Assume \(P<Q\), \(m=2PQ\), \(A[2]=B[2]=A[N]=B[N]=0\), and
\(A[P],B[P]\ne0\). The disjoint-slice lemma in direction \(P\) makes
both members decompose into cellwise pure \(Q\)- or 2-lines; a globally
pure member tiles and gives a common-complement lift. Otherwise each
member contains \(Q\)-lines, giving \(A[Q]=B[Q]=0\). The trace lemma now
uses the coordinates mod \(Q\) and parity, since the two directions are
\(Q\) and 2. Write \(|A_Q|=2Qc\), \(0<c<P\). The trace in \(B\) implies
\(P\mid |B_{v,z}|\) for all \(v\bmod Q,z\bmod2\).

Let \(n_{v,z}\) be the number of \(Q\)-lines of \(B\) in that slice.
Each such line uses one low \(P\) residue, and two \(Q\)-lines in this
slice with the same low \(P\) residue would give order \(P\), forbidden
by \(A[P]\ne0\). Thus \(0\le n_{v,z}\le P\). The 2-lines contribute
equally to the two parities in each \(v\), so
\(P\mid (n_{v,0}-n_{v,1})\). As \(B[2]=0\), these differences sum to
zero. If a difference is nonzero, some difference is \(P\) and another
\(-P\), so \(|B_Q|\ge2PQ=m\), a contradiction to mixedness. Therefore
each difference is zero; as \(B[Q]=0\), every joint slice has size
\(P\). This cannot contain any \(Q\)-line, another contradiction. This
does not treat signatures with a missing large-prime low mode instead.

\subsubsection{\texorpdfstring{Balanced subcase \(R=2\) with the same
large-prime low mode nonzero on both
sides}{Balanced subcase R=2 with the same large-prime low mode nonzero on both sides}}\label{balanced-subcase-r2-with-the-same-large-prime-low-mode-nonzero-on-both-sides}

Assume \(P<Q\), \(m=2PQ\), \(A[2]=B[2]=A[N]=B[N]=0\), \(A[Q],B[Q]\ne0\).
The disjoint-slice lemma in the odd \(Q\) direction yields \(P\)- and
2-line decompositions for both sides. If either is globally pure it
tiles and the other does by common-complement lifting. Otherwise
\(A[P]=B[P]=0\) by the presence of \(P\)-lines; since \(P^2\nmid m\),
\(A[P^2],B[P^2]\ne0\). Also \(A[Q^2]=B[Q^2]=0\): if one side had both
\(Q,Q^2\) nonzero, the other would project injectively when the entire
\(Q^2\) coordinate is deleted, impossible because \(2PQ>2P^2\).

For each full \(y\in\mathbb Z_{Q^2}\) and parity \(z\), all \(A\) points
at \((y,z)\) lie in one mod-\(P\) class of \(x\), as \(B[P^2]\ne0\).
Thus there are at most \(P\) points at \((y,z)\), and if there is a
\(P\)-line there it fills the entire slice. In that event there cannot
be any 2-line at this \(y\), because such a line would intersect the
full \(P\)-line at the given parity, or violate the mod-\(P\)
restriction. Counting \(A\) at \(y\) over both parities now gives an
integer \(t(y)\in[0,2P]\); if any \(P\)-line is present at this \(y\),
then \(t(y)=P\) or \(2P\), otherwise \(t(y)\) is even. By \(A[Q^2]=0\),
\(t(y)\) is constant, say \(t_v\), across the \(Q\) high digits of each
mod-\(Q\) class \(v\). We have \(\sum_v t_v=2P\). If some \(t_v=2P\),
\(A\) is contained in one proper mod-\(Q\) coset and tiles. Otherwise
every class with \(P\)-lines has \(t_v=P\), and each high digit in it
contributes exactly one \(P\)-line because \(P\) is odd. If there are
two such classes, \(A\) is globally \(P\)-periodic; if there is exactly
one, the residual \(PQ\) points would all have to be covered by 2-lines,
impossible. This handles the same large-prime signature without
numerical certificates, and does not assert anything about crossed
signatures.

\subsubsection{\texorpdfstring{Balanced \(R=2\): crossed signatures and
a missing smaller-prime low
mode}{Balanced R=2: crossed signatures and a missing smaller-prime low mode}}\label{balanced-r2-crossed-signatures-and-a-missing-smaller-prime-low-mode}

Keep \(P<Q,\ m=2PQ\) and both singleton modes and both top modes zero.
If \(B[P]\ne0\) and \(A[Q]=0\), the disjoint-slice lemma gives \(A\) as
disjoint \(Q\)- and 2-lines. Each of its mod-\(Q\) slices has size
\(2P\), so writing that size as \(Qn+2t\) forces \(n\) even, and \(Q>P\)
forces \(n=0\). Thus \(A\) is 2-periodic and both tile by the known
reduction. In particular this subsumes the same-small-prime subcase
above.

Consider crossed signatures, \(A[P]\ne0\), \(B[Q]\ne0\). The
disjoint-slice lemma gives \(A=A_P\sqcup A_2\) and \(B=B_Q\sqcup B_2\),
taking both mixed (otherwise apply the periodic reduction). In
particular \(A[Q]=B[P]=0\). We have \(B[P^2]\ne0\) since \(v_P(m)=1\).

Let \(|B_Q|=2Qc\), \(0<c<P\). The projection onto the \(B_Q\) characters
commutes with the mod-\(Q\) and parity projections on \(\ell^2(A)\), the
latter by the 2-periodic complementary part. Thus every \(A_{v,z}\) with
\(v\bmod Q\) and \(z\bmod2\) has size divisible by \(P\). Writing
\(|A_{v,z}|=P n_{v,z}+t_v\), where \(t_v\) is the number of 2-lines in
that \(v\) (the same in either parity), shows \(P\mid t_v\). As
\(|A_{v,0}|+|A_{v,1}|=2P\), each \(v\) either has exactly \(P\) full
2-lines and no \(P\)-lines, or has exactly two \(P\)-lines and no
2-lines. Interchanging the roles similarly shows each mod-\(P\) class
\(u\) of \(B\) either has \(Q\) full 2-lines or exactly two \(Q\)-lines.

Fix a mod-\(P\) class of \(B\) containing its two \(Q\)-lines. Its
coefficient in the primitive \(P^2 Q\) evaluation is
\(Q(\zeta_P^{i_0}\zeta_Q^{b_0}+\zeta_P^{i_1}\zeta_Q^{b_1})\), where the
\(i\)'s are high \(P\) digits and the \(b\)'s low \(Q\) digits. This
coefficient cannot vanish (the two roots have odd order), so
\(B[P^2Q]\ne0\). Thus within each fixed \(v\bmod Q\) and parity of
\(A\), avoidance of orders \(P^2,P^2Q\) puts all \(x\)'s into a single
mod-\(P\) class, and avoidance of \(Q\) ensures no two points there use
the same \(x\). In the case of two \(P\)-lines in \(v\), they cannot be
in the same parity by this capacity \(P\). Hence each \(v,z\) has
exactly \(P\) points with distinct \(x\)'s, all in one mod-\(P\) class.
Adding \[
 \{0,\ldots,P-1\}\ \times\ Q\mathbb Z_{Q^2}\ \times\ \{0\}
\] fills each \(v,z\) slice uniquely: the \(Q\)-translations fill the
second-coordinate fiber independently of the \(x\) translation, and the
\(P\) distinct \(x\)'s are the full high-\(P\) coset. Reversing the
proof for \(B\) (the reciprocal \(A[Q^2P]\ne0\) comes from the
segregated pair of \(P\)-lines) proves tiling for both.

Consequently the balanced signatures with each side having some nonzero
odd-prime low mode all close. If one side has both odd-prime low modes
zero, and the other is missing its small prime \(P\), the first
paragraph gives bilateral tiling. If instead the latter is missing its
large prime \(Q\), then it has \(Q^2\) zero by projection packing, and
both members satisfy (T1). In these two remaining signatures one member
has all three low modes zero, so the following balanced low-zero argument
applies (here \(R=2<Q\)).

\subsubsection{Balanced low-zero signature, where the singleton is not
largest}\label{balanced-low-zero-signature-where-the-singleton-is-not-largest}

Let \(m=PQR,\ P<Q,\ R<Q\), now allowing \(P=2\) as well. Suppose a
member \(A\) has \(A[P]=A[Q]=A[R]=0\). Then \(A[P^2],A[Q^2]\ne0\). I
claim \(A[P^2Q^2]\ne0\). Otherwise project to the odd-factor grid (or to
the \(P^2,Q^2\) grid if \(P=2\)) and apply two-prime Lam--Leung in each
low \((P,Q)\) cell, with multiplicities allowed. Summing over each fixed
low \(Q\) class gives \(P a+Q b=PR\) for its total numbers of
\(P,Q\)-cycles \(a,b\). Since \(P\mid b\) and \(Q>R\), \(b=0\). All
projected cycles are \(P\)-cycles, giving \(A[P^2]=0\), contradiction.

Consequently the Delsarte equality with \(f=(1+u_P)(1+u_Q)\) used above
forces \(B[P^2]=B[Q^2]=B[N]=0\): \(f\) is positive at each physical
point of these orders (and at the origin). Thus \(B[P],B[Q]\ne0\). If
\(A[N]=0\), its modular cells decompose into \(P\)- or \(R\)-lines by
disjointness in the \(Q\) direction (\(Q\ge3\)); the \(P\)-line option
is forbidden by \(B[P]\ne0\). Thus the periodic reduction applies. If
\(A[N]\ne0\), then \(B\) avoids both orders \(P^2Q^2,N\) since both
\(A\) modes are nonzero. Any two elements of \(B\) whose low \(P,Q\)
residues both differ have one of those orders, depending only on whether
\(z\) agrees. It follows that \(B\) lies in a single low \(P\) or low
\(Q\) class, giving the proper-coset reduction. Both cases tile
bilaterally.

For \(R=2\) this closes the remaining balanced signatures from the
preceding argument. Indeed in every still-open such
signature one member has all three low modes zero. Therefore \textbf{for
\(R=2\), every spectral set with divisor cardinality tiles}: the odd
sizes and prime-power-coindex cases were already proved, and the
remaining even divisor \(2PQ\) is covered by the preceding cases. The
next two paragraphs cover the even nondivisors with both order-2 modes
zero.

\subsubsection{\texorpdfstring{Even nondivisor at \(R=2\): both members
have all their low modes
zero}{Even nondivisor at R=2: both members have all their low modes zero}}\label{even-nondivisor-at-r2-both-members-have-all-their-low-modes-zero}

Let \(P<Q\) be odd, \(R=2,\ m=2kPQ\), \(2\le k<P\), and suppose
\(A[2],A[P],A[Q],B[2],B[P],B[Q]\) all vanish. By the prior proper-coset
reduction assume \(A[N]=B[N]=0\). The valuation bound gives nonzero
\(P^2,Q^2\) modes for either member. High-digit packing forces
\(A[P^2Q^2]=B[P^2Q^2]=0\) since \(m>2PQ\). As above, each actual parity
slice inside each low \((P,Q)\) cell then vanishes at primitive \(PQ\),
so decomposes into disjoint complete parallel lines of one type. In
particular both members decompose into actual \(P\)- and \(Q\)-lines,
and both types must occur, else periodicity contradicts nondivisibility.

In \(B\), fix a low \(Q\) residue \(v\) and a parity \(z\). If a
\(Q\)-line occurs, every point of \(B\) in this \((v,z)\) slice lies in
the same low \(P\) class as the \(Q\)-line: pair it with the member of
the \(Q\)-line at the same full \(y\) coordinate, and if low \(P\)
differs the difference order is \(P^2\), forbidden by \(A[P^2]\ne0\).
Consequently this whole \((v,z)\) slice is one cell and consists only of
\(Q\)-lines. Choose \(v\) in which at least one \(Q\)-line occurs. In
that \(v\), the total mass \(2kP\) is \(P a+Q b\) where \(b>0\) counts
the \(Q\)-lines. Thus \(P\mid b\), and \(2k<2Q\) forces \(b=P\). Because
\(Q\nmid 2k\), there must also be \(P\)-lines in this \(v\). There are
only two parity layers, so the \(Q\)-lines all lie in one parity layer,
inside a common low \((P,Q)\) cell. There are \(P\) such lines, filling
that entire high-digit \(P\times Q\) grid. It supplies a difference of
order \(PQ\), so \(A[PQ]=0\). Together with \(A[P]=A[Q]=0\), this gives
exactly \(2k\) points of \(A\) in every low \((P,Q)\) cell. But the same
reasoning with \(A\) and \(B\) exchanged forces a full \(P\times Q\)
grid in a cell of \(A\), contradicting \(2k<PQ\).

Thus for \(R=2\) the only remaining nondivisor family is \(m=2kPQ\),
both order-2 modes zero, with at least one member having a nonzero
odd-prime low mode. The simultaneous-low-zero case is no longer a gap.

\subsubsection{\texorpdfstring{Finish the remaining even nondivisors at
\(R=2\)}{Finish the remaining even nondivisors at R=2}}\label{finish-the-remaining-even-nondivisors-at-r2}

The following observation works also for odd \(R\), when both singleton
modes and both top modes vanish. Suppose \(m=kPQR,\ 2\le k<\min(P,Q)\).
By the divisor reductions no other nondivisor can occur if both
square-prime factors and \(R\) divide the size. Assume \(A[P]\ne0\).
When \(P\) is odd, the disjoint-slice lemma in the \(P\) direction gives
\(B\) as unions of \(Q\)-lines and \(R\)-lines. Either global pure type
would be periodic, forbidden for a nondivisor. Thus \(A[Q]=0\) by the
existence of a \(Q\)-line, and \(A[Q^2]\ne0\) by \(Q^2\nmid m\).
Moreover \(B[R]=0\) implies each \(B_z\) has \(kPQ\) points.

If \(A[P^2Q^2]\ne0\), each \(B_z\) is confined to a single low \(P\)
class or a single low \(Q\) class (otherwise a pair supplies order
\(P^2 Q^2\)). In a low \(P\) class there are at most \(P\) choices of
full \(x\); for each fixed \(x,z\), \(A[Q^2]\ne0\) confines \(y\) to a
single low \(Q\) class, so at most \(Q\) choices. In a low \(Q\) class
there are at most \(Q\) choices of full \(y\); for each fixed \(y,z\),
\(A[P]\ne0\) allows at most one \(x\) per low \(P\) class, so at most
\(P\) choices. Both give \(|B_z|\le PQ\), contradiction. This forces
\(A[P^2Q^2]=0\). The same statement holds with \(P\) and \(Q\) swapped
when the missing low mode is \(Q\). When both \(A[P]\) and \(A[Q]\) are
zero, \(A[P^2]\) and \(A[Q^2]\) are nonzero and ordinary high-digit
packing forces \(A[P^2Q^2]=0\). By symmetry \(B[P^2Q^2]=0\) as well.

Since \(B[P^2Q^2]=B[N]=0\), each fixed \(z\) cell of \(B\) individually
vanishes at primitive \(PQ\), and is covered by actual \(P\)- or
\(Q\)-lines. But \(A[P]\ne0\) forbids every \(P\)-line, so \(B\) is
globally \(Q\)-periodic, contradiction. The argument handles any nonzero
odd-prime low mode of either member. The situation where all low modes
of both sides vanish was covered at \(R=2\) by the preceding proof.

\textbf{Conclusion at \(R=2\):} the preceding arguments together with
the previous supplement give the full mathematical spectral-to-tiling
theorem on \(\mathbb Z_{2P^2Q^2}\) for odd \(P,Q\). The reverse
direction was already known. This does not cover the distinct cases in
which 2 is a squared coordinate, or the odd-prime families with
different singleton. This appendix is handwritten mathematics, not Lean
verification.

\subsection{Other singleton orders: balanced size and both top modes
zero}\label{other-singleton-orders-balanced-size-and-both-top-modes-zero}

Assume \(m=PQR,\ P<Q\), with \(P,Q\) odd, and \(A[N]=B[N]=0\). Here are
further bilateral reductions.

\begin{itemize}
\tightlist
\item
  If both low \(P,Q\) modes of one member are nonzero, the other member
  is purely \(R\)-periodic: slice in direction \(Q\), and exclude
  \(P\)-lines. A nonzero singleton mode is already covered above.
\item
  If some member \(A\) has all three low modes zero, its tiling was
  proved above for \(R<Q\). For \(R>Q\) one first forces \(A[QR]=0\), as
  follows. If \(A[Q^2R]=0\), in each low \(Q\) class use Lam--Leung on
  the projected \(Q\times R\) grid of mass \(PR\); the number of
  \(Q\)-cycles must be a multiple of \(R\), hence zero because \(Q>P\),
  giving uniform \(R\) marginal in each class and \(A[QR]=0\). Otherwise
  if \(A[QR]\ne0\), the differences of \(B\) avoid \(Q^2,QR,Q^2R\). At
  each fixed full \(x\), the first and third exclusions put \(B\) in a
  single low \(Q\) class. Its high \(Q\) digit and \(z\) cannot both
  differ between two points by the second exclusion, so at most
  \(\max(Q,R)=R\) points occur at each \(x\). This yields
  \(m\le P^2R<PQR\), contradiction. Hence \(A[QR]=0\). If
  \(A[P^2Q^2]=0\), top vanishing then makes each fixed-\(z\) cell \(P\)-
  or \(Q\)-line decomposable. But each low \(Q,z\) slice has mass
  \(P<Q\) by uniformity of the \(QR\) marginal. Thus all lines are
  \(P\)-lines, contradicting \(A[P^2]\ne0\). Now \(A[P^2Q^2]\ne0\), and
  the previous Delsarte equality and \(Q\)-slice argument force
  \(R\)-periodicity exactly as before.
\item
  If a member \(A\) has \(A[P]\ne0\) and \(B[Q]=0\), then \(B\) consists
  of \(Q\)- and \(R\)-lines. At any low \(Q\) class the mass
  \(PR=Q a+R b\) forces \(R\mid a\), hence \(a=0\) since \(Q>P\). So
  \(B\) is \(R\)-periodic. This covers the same missing small-prime
  signature, and otherwise requires the other member to have nonzero
  large-prime low mode.
\item
  For \(A[Q],B[Q]\ne0\) and both low \(P,R\) modes zero, generalize the
  same large-prime proof at \(R=2\) above. Both sides consist of \(P\)-
  and \(R\)-lines; both have \(Q^2\) zero by packing and \(P^2\) nonzero
  by valuation. At fixed full \(y,z\), a \(P\)-line uses the whole
  allowed \(P\)-coset and excludes any \(R\)-line at that \(y\). In each
  low \(Q\) class the count \(t_v\) per full \(y\) is constant. If a
  class contains both a full \(y\) with a \(P\)-line and one without,
  \(t_v\) is divisible by both \(P\) and \(R\); thus \(t_v=PR\), forcing
  the whole set into that low \(Q\) class. Otherwise, in every class
  that has a \(P\)-line, \(t_v=P k_v\), \(k_v>0\), while in all others
  \(t_v=R\ell_v\). The sum \(P\sum k_v+R\sum\ell_v=PR\) precludes both
  contributions positive, by coprimality. So a proper coset or a
  periodic reduction applies.
\item
  In the crossed signature \(A[P],B[Q]\ne0\) and \(R<Q\), generalize the
  \(R=2\) crossed proof: \(A=A_P\sqcup A_R,\ B=B_Q\sqcup B_R\). If
  neither side is periodic, mixedness gives \(A[Q]=B[P]=0\). The trace
  using \(Q,R\) shows \(P\mid|A_{v,z}|\) and hence \(P\mid t_v\), where
  \(t_v\) counts the \(R\)-lines of \(A\) at low \(Q\) class \(v\). The
  marginal total is \(PR\), so either \(t_v=P\) and no \(P\)-lines, or
  \(t_v=0\) and exactly \(R\) \(P\)-lines. Likewise each low \(P\) class
  of \(B\) either has \(Q\) \(R\)-lines or exactly \(R\) \(Q\)-lines. A
  class of the latter kind gives a primitive \(P^2Q\) basis coefficient
  equal to \(Q\) times a sum of \(R\) roots of order dividing \(PQ\).
  Such a positive sum cannot vanish: by Lam--Leung its mass would be
  \(P a+Q b=R\), impossible for prime \(R<Q\) distinct from \(P\). Thus
  \(B[P^2Q]\ne0\), alongside \(B[P^2],B[Q]\ne0\). Each \(A_{v,z}\) has
  one low \(P\) class and contains at most one point at each full \(x\),
  exactly as in the \(R=2\) crossed proof. So every \(R\) \(P\)-lines of
  a class must occupy distinct \(z\)'s, and again \(|A_{v,z}|=P\) with
  \(x\)'s a full high-\(P\) coset. The same explicit complement tiles.
  Repeating the reciprocal argument tiles \(B\). This method does not
  guarantee \(B[P^2Q]\ne0\) if \(R>Q\) is representable as a positive
  combination of \(P,Q\).
\end{itemize}

In particular, with both squared primes odd, the balanced case and both
top modes zero is closed when \(R<Q\), without the companion proof or
LP. The following sections address the other crossed signatures and the
lone nonzero top mode.

\subsubsection{\texorpdfstring{Complete the crossed, both-top-zero
balanced case for arbitrary
\(R\)}{Complete the crossed, both-top-zero balanced case for arbitrary R}}\label{complete-the-crossed-both-top-zero-balanced-case-for-arbitrary-r}

Continue with the crossed-signature decompositions from the last bullet.
If needed, both singleton modes may be taken zero by the earlier
nonzero-singleton result. Keep the notation \(W\subsetneq\mathbb Z_Q\)
for low \(Q\) classes of \(A\) with \(R\) \(P\)-lines, and
\(U\subsetneq\mathbb Z_P\) for low \(P\) classes of \(B\) with \(R\)
\(Q\)-lines. Both sets are nonempty if no periodic case applies. Since
\(B[R]=0\), every \(z\)-slice of \(B\) has mass \(PQ\). Its \(R\)-line
part contributes the same amount in each \(z\), so the number of
\(Q\)-lines in any such slice is exactly \(|U|<P\). Reciprocally each
\(z\)-slice of \(A\) has exactly \(|W|<Q\) \(P\)-lines.

If \(B[P^2Q]\ne0\) we can already use the complement argument in the
last bullet. If it vanishes, I claim \[
 B[P^2QR]\ne0,\qquad B[P^2R]\ne0.
\] If \(B[P^2QR]=0\) as well, the local primitive \(PQ\) evaluations of
\(B_Q\) are zero at every \(u,z\) by inversion along \(R\), since the
complementary \(R\)-lines vanish at positive \(R\) and within \(U\)
there are no such lines. At some \(u,z\) this is a nonempty sum of
strictly fewer than \(P\) roots of order dividing \(PQ\), impossible by
the two-prime cycle theorem. If instead \(B[P^2R]=0\), the primitive
\(P\) evaluation of the high-\(P\) count vector of \(Q\)-lines at each
fixed \(u\in U\) is constant across \(z\). Indeed \(B[P^2R]=0\) first
gives equality of the \(P^2\) evaluations across \(z\) by cyclotomy at
\(R\), and then separation by low \(P\) gives the claim, after dividing
out the common mass \(Q\) of each line. Two such count vectors differ by
a constant integer vector. Their sizes are strictly below \(P\), so a
nonzero constant difference is impossible: one vector would have all
\(P\) coefficients at least one. Thus the counts are identical across
\(z\). They must have exactly one common occupied index of multiplicity
one, since total line count at this \(u\) is \(R\). The primitive
\(P^2Q\) coefficient there is consequently a fixed primitive \(P\) phase
times \(Q\) times a sum of \(R\) \(Q\)-th roots, nonzero since
\(Q\nmid R\). This contradicts \(B[P^2Q]=0\), proving both claims.

Now consider a low \(Q\) class \(v\) in \(A\). For points in
\emph{different} \(z\)'s, with differing low \(P\), the difference has
order \(P^2R\) or \(P^2QR\); both are forbidden. There are always points
in two distinct \(z\)'s in this \(v\): for \(R\)-line classes that is
automatic, and for \(v\in W\) the \(R\) \(P\)-lines cannot all fit in
one \(z\) whenever \(|W|<R\). In the newly needed range \(R>Q\), this
follows from \(|W|<Q\). Thus all points in each \(v\) share their low
\(P\) coordinate. In each \(v,z\), avoiding \(Q\) (since \(B[Q]\ne0\))
ensures distinct full \(x\)'s, giving capacity \(P\), and the marginal
\(PR\) forces equality in all slices. The previous explicit complement
tiles. In the reciprocal argument \(R>Q>P>|U|\) gives the corresponding
two-\(z\) property. When \(A[Q^2P]=A[Q^2PR]=0\), every \(v,z\) primitive
\(PQ\) count of \(P\)-line locations vanishes, and has mass less than
\(Q\) as \(|W|<Q\), so it must consist only of \(P\)-cycles (if
nonempty). Its mass is a multiple of \(P\). Summing these masses across
\(z\) in each \(v\in W\) gives \(R\), not divisible by \(P\), a
contradiction. For the remaining implication
\(A[Q^2P]=0\Rightarrow A[Q^2R]\ne0\), the same high-digit argument
applies with the bound \(|W|<Q\): if \(A[Q^2R]=0\) too, each \(v\in W\)
would have exactly one \(P\)-line per \(z\), all with the same high
\(Q\) digit, leaving a sum of \(R\) \(P\)-th roots that cannot vanish.
This proves the reciprocal tiling and completes the crossed case for all
orderings when \(P,Q\) are odd.

The arguments so far handle the balanced case with both top modes zero
when the squared primes are odd. The lone-top and odd nondivisor cases
are taken up next, and the even squared coordinate is treated in
Section~\ref{the-even-squared-coordinate-gmathbb-z_4timesmathbb-z_q2timesmathbb-z_r}.

\subsection{Lone nonzero top at balanced size, with odd squared
primes}\label{lone-nonzero-top-at-balanced-size-with-odd-squared-primes}

Let \(P<Q\) both odd, \(m=PQR\), \(A[N]\ne0,\ B[N]=0\). If \(R=2\) use
the earlier proper-coset lemma. Hence take \(R\ge3\). After the previous
reductions we may assume \(A[R]=0\), both members aperiodic, and no
proper coset for either. The low-residue projection of \(B\) is a cross
or tetrahedron.

If \(A[Q]\ne0\), the \(Q\)-slice lemma decomposes every low \((P,Q)\)
cell of \(B\) into either \(P\)- or \(R\)-lines, not both. In a
tetrahedron, every occupied \((P,Q)\) pair has unique \(z\), so only
\(P\)-lines can occur; this is periodic. In a cross, only in the central
\((P,Q)\) column can \(R\)-lines occur. If the center has none, \(B\) is
again \(P\)-periodic. If it has some, that central column is purely
\(R\)-lines. Since \(B\) avoids pure \(Q\), at most one \(R\)-line
occurs for each high-\(P\) digit there, giving at most \(PR\) points.
For the same reason each noncentral arm cell at the fixed central \(z\)
contains at most one \(P\)-line, giving at most \(P\) points. Thus
\(m\le P(R+P+Q-2)<PQR\), as \((Q-1)R>P+Q-2\). Contradiction.

If \(A[P]\ne0\), interchange \(P,Q\) in the description (not in their
relative size): the tetrahedron yields \(Q\)-periodicity; in the cross
the central column must be purely \(R\)-lines and each noncentral cell
at most one \(Q\)-line. In particular a noncentral \(Q\) residue has
mass \(Q\), not \(PR\), so \(B[Q]\ne0\). The size bound forces
\(B[Q^2]=0\), else \(A\) would project injectively on deleting its
\(Q^2\) coordinate, giving \(m\le P^2R\). Now in the central column the
counts of \(R\)-lines at each high \(Q\) digit must be constant, since
\(Q\)-lines vanish at \(Q^2\) and no other mod-\(Q\) coordinate mixes
with the center in the coefficient expansion. There is at most one
\(R\)-line at each high \(Q\) digit, by avoidance of pure \(P\), and at
least one overall. Thus the center has exactly \(Q\) such lines,
yielding mass \(QR\). If \(R>Q\), the arm count would give
\(PQR\le QR+(P+Q-2)Q\), impossible since \((P-1)R>P+Q-2\).

If \(R<Q\), in that same cross \(B[R]\ne0\): only \(Q\)-lines contribute
to this coefficient and they all lie in the central \(z\). Thus \(A\)
projects injectively ignoring \(z\). Also \(A[P^2Q^2]=0\), since its
nonvanishing together with \(A[N]\ne0\) would put \(B\) into a proper
\(P\) or \(Q\) coset. Hence the projected cells of \(A\) consist of pure
\(P\)- or \(Q\)-lines. No projected \(Q\)-line is possible: its \(Q>R\)
points yield two original points at the same \(z\), a pure \(Q\)
difference forbidden by \(B[Q]\ne0\). Further \(B[PR]\ne0\): the
\(R\)-lines contribute zero, and the \(Q\)-lines are at one \(z\); if
their \(P\) marginal were uniform, their number \((P-1)R\) would be
divisible by \(P\), impossible. So all projected \(P\)-lines of \(A\)
lift with constant \(z\), since otherwise an order \(PR\) difference
occurs. This proves periodicity and bilateral tiling.

Finally if \(A[P]=A[Q]=A[R]=0\), the case \(R<Q\) is already covered.
For \(R>Q\), if \(B[R]=0\), its low projection cannot be a tetrahedron
as it must meet all \(R>2\) slices. In a cross every noncentral \(z\)
has mass \(PQ\) and one low \((P,Q)\) pair, so fills its high-digit
grid. Two such slices yield all nonempty pure and mixed difference
orders dividing \(PQR\), so \(A[d]=0\) for \(1<d\mid PQR\). The uniform
projection onto the low \((P,Q,R)\) coordinates has multiplicity one;
the high-\(P,Q\) subgroup tiles with \(A\). In fact the preceding proof
of \(A[QR]=0\) for \(R>Q\) also works without any top-mode assumption.
Since every \(A\) low \((Q,R)\) fiber has exactly \(P\) points, and
\(B[R]=0\) led to \(A\) tiling, one still needs the other direction if
the named target was \(B\); the uniform low projection of \(A\) alone
was not used to declare \(B\) tiled.

For the remaining \(R>Q\) configurations with all low modes of \(A\)
zero, the next argument excludes \(B[R]=0\).
Section~\ref{closing-the-odd-prime-balanced-lone-top-branch-the-fourier-missing-block-argument}
excludes \(B[R]\ne0\).

\subsubsection{\texorpdfstring{The lone-top \(R>Q\) subcase with
\(B[R]=0\) is
bilateral}{The lone-top R\textgreater Q subcase with B{[}R{]}=0 is bilateral}}\label{the-lone-top-rq-subcase-with-br0-is-bilateral}

In the preceding last subcase, the actual \(B[R]=0\) configuration is
contradictory without relying on universal-complement lifting. We showed
the low projection of \(A\) has multiplicity one. Also each of the
\(R-1\) noncentral layers of \(B\) is the full high-\((P,Q)\) subgroup
translated by the \emph{same} low anchor \((u_*,v_*)\), at its own
\(z\). For each noncentral frequency layer, take the finite Fourier
change of basis in the \(P\) and \(Q\) high coordinates of its columns
in the spectral matrix. This produces one column supported on each low
spatial \((P,Q)\) pair. On that pair, whose \(R\) points have exactly
one at each spatial \(z\), these \(R-1\) columns are the \(R\)-Fourier
vectors with the central frequency missing, multiplied by the same
diagonal phase supplied by the low anchor \((u_*,v_*)\). Orthogonality
forces the restriction of every central-layer column to that pair to be
proportional to the missing Fourier vector, with that same diagonal
phase.

Dividing a central-layer column by that missing-vector phase shows that
on each spatial low pair,
\(\zeta_{P^2}^{(x_b-u_*)x}\zeta_{Q^2}^{(y_b-v_*)y}\) is independent of
the spatial \(z\). If some \(b\) differs from \(u_*\) in low \(P\), this
forces the high \(P\) digit within that spatial low pair to be
independent of \(z\): the ratio of two entries factors as a \(P\)-th
root times a \(Q\)-th root, and each must be \(1\). Likewise for \(Q\).
Since \(B\) is in no proper coset, both types of \(b\) exist in the
central layer. Thus the full spatial \((x,y)\) is independent of \(z\)
in every low pair, and \(A\) is \(R\)-periodic, contrary to
\(A[N]\ne0\). This leaves \(B[R]\ne0\) in the lone-top, balanced,
\(R>Q\), all-low-zero \(A\) configuration.

\subsection{\texorpdfstring{Nondivisor with odd \(P<Q<R\), both top and
both low singleton modes
zero}{Nondivisor with odd P\textless Q\textless R, both top and both low singleton modes zero}}\label{nondivisor-with-odd-pqr-both-top-and-both-low-singleton-modes-zero}

Let \(m=kPQR,\ 2\le k<P\), and suppose \(A[N]=B[N]=A[R]=B[R]=0\).
Initially by the packing argument for a nonzero low mode (last \(R=2\)
section, whose argument works for every \(R\) in this situation), we may
assume both members have all low \(P,Q\) modes zero. Thus both
\(P^2,Q^2\) modes are nonzero. The high-digit packing bound gives both
\(P^2Q^2\) modes zero. With the top zeros, each actual fixed-\(z\) cell
is a union of parallel \(P\)- or \(Q\)-lines. If either member has just
one line type globally it is periodic, impossible.

We first force \(A[PQ]=B[PQ]=0\). In each \(B_z\) there are
\(P a_z+Q b_z=kPQ\) points, with \(a_z,b_z\) the numbers of
\(P,Q\)-lines; in particular \(Q\mid a_z\). If \(A[PQ]\ne0\), no fixed
\(z\) cell of \(B\) can contain two parallel lines, since these supply
an order \(PQ\) difference. At any low \(P\) residue in \(B_z\), the
presence of a \(P\)-line confines all points there to its same low \(Q\)
residue: pair any point with the point on the line at its same full
\(x\); differing low \(Q\)'s would give order \(Q^2\), forbidden by
\(A[Q^2]\ne0\). Thus there is at most one \(P\)-line per low \(P\)
class, giving \(a_z\le P<Q\) and hence \(a_z=0\) for every \(z\),
contradiction. Symmetry gives the claim.

Next \(A[PQR]=B[PQR]=0\). If \(A[PQR]\ne0\), each modular cell of \(B\)
has one line type across all \(z\)'s. Mixed types at the same \(z\) are
already excluded, and a \(P\)-line and a \(Q\)-line at different \(z\)
supply an order \(PQR\) difference by choosing both high digits
distinct. But the low \(PQ\) marginal of \(B\) is uniform, of value
\(kR\), not divisible by \(P\) or \(Q\), contradicting that the cell
consists exclusively of one line type. Symmetry gives the other claim.

The following uses only elementary nonnegative functions. Put
\(w=u_R/(R-1)\in\{1,-1/(R-1)\}\). If \(A[PR]\ne0\), the nonnegative test
\((1+u_Q)(1+v_Pw)\) forces \(A[P Q^2 R]=0\), since it has mean one,
Fourier support \(\{1,Q^2,PR,PQ^2R\}\) and origin \(PQ>N/m\). If
\(A[QR]\ne0\), a test for the same conclusion is
\(1+\frac12u_Q+\frac12(v_Q+v_Pu_Q)w\). To verify positivity, separate
\(u_Q=Q-1,-1,0\). If \(u_Q=Q-1\), \(v_Q+v_Pu_Q\) is either \(0\) or
\(P(Q-1)\), so the latter minimum is \(1+(Q-1)/2-P(Q-1)/(2(R-1))\ge0\).
If \(u_Q=-1\) the term equals \(Q-P\) or \(Q\), and the possible minimum
is \(1/2-Q/(2(R-1))\ge0\). If \(u_Q=0\), \(v_Q=-1\), so positivity is
immediate. Its origin \((PQ+Q-P+1)/2\) is \(>PQ/2\ge N/m\).

Whenever \(A[P Q^2 R]=0\), the \(P\)-line part of \(A\) descends through
its order-\(P\) periods to a set in
\(\mathbb Z_P\times\mathbb Z_{Q^2}\times\mathbb Z_R\) with top
evaluation zero. The low \(P\) slices there are disjoint within each low
\(Q\) cell: a pure quotient \(P\) difference would lift to a pure
\(P^2\) difference in \(A\), forbidden by \(B[P^2]\ne0\). The
disjoint-slice lemma gives \(PQ\)- or \(PR\)-blocks upon lifting. At
least one \(PR\)-block occurs because \(A[Q^2]\ne0\) and all \(Q\)-lines
and \(PQ\)-blocks vanish at that order. So there are order-\(PR\)
differences and \(B[PR]=0\). Likewise if \(A[QR]\ne0\), the test
\((1+u_P)(1+v_Q w)\) proves \(A[P^2QR]=0\), and the analogous quotient
of the \(Q\)-lines proves \(B[QR]=0\). In all product tests the factor
\(1+v_s w\) is nonnegative since \(R>s\).

It follows that if \(A[QR]\ne0\), then both \(B[PR]\) and \(B[QR]\) are
zero. If \(A[PR]\ne0\), then \(B[PR]=0\) and \(B[QR]\ne0\) would force
\(A[PR]=0\) by the symmetric implication above, contradiction. Thus
either one member has both \(PR,QR\) zero, or the hypotheses already
give a contradiction.

For the member \(S\) with both zeros, all seven nontrivial low modes and
\(P^2Q^2,N\) vanish. Define \(g=1_{\{0\}}+(P-1)^{-1}1_{O_{PQ}}\), with
\(O_{PQ}\) the set of elements of order \(PQ\) in the physical group. It
is nonnegative, \(g(0)=1\), \(\widehat g(0)=Q\), and \(\widehat g\) is
nonpositive on all other frequencies where \(S\) could be nonzero: for
\(P\)-exponent 2 and \(Q\)-exponent at most 1 it is \(1-(Q-1)/(P-1)<0\),
and for \(Q\)-exponent 2 and \(P\)-exponent at most 1 it is \(0\). (The
other nonzero orders are the stated zeros of \(S\).) Parseval applied to
the nonnegative normalized autocorrelation gives \(1\le Qm/N\), so
\(m\ge P^2QR\), contradicting \(k<P\).

\section{Closing the odd-prime balanced lone-top branch: the Fourier
missing-block
argument}\label{closing-the-odd-prime-balanced-lone-top-branch-the-fourier-missing-block-argument}

Retain the notation from the preceding reductions. Let \(P<Q<R\) be odd
primes, \(m=PQR\), \(A[N]\ne0\), \(B[N]=0\), and \(A[P]=A[Q]=A[R]=0\).
We assume that neither member is in a proper coset or periodic, since
the already established smaller-group and common-complement reductions
deal with those cases. By the earlier notes we may also assume
\(B[R]\ne0\). This settles the remaining \emph{balanced} lone-top case
with odd primes.

\subsubsection{1. The central column of the spectrum is large and
supplies the mixed low
zeros}\label{the-central-column-of-the-spectrum-is-large-and-supplies-the-mixed-low-zeros}

The low-residue projection of \(B\) is a three-axis cross or
tetrahedron. Also \(A[P^2],A[Q^2]\ne0\) by valuation. If it is a
tetrahedron, each of the at most four low \((P,Q)\) cells has a unique
\(z\), so \(|B|\le4PQ<PQR\), since \(R\ge7\). Thus it is a cross.
Translate its center low \((P,Q,R)\) coordinates to zero. Write \(B_0\)
for its central column (both low \(P,Q\) digits zero, any \(z\)); all
other points lie on the \(P\)- or \(Q\)-arms at \(z=0\).

The \(P\)-arm has size at most \(PQ\): for fixed full \(y\) there, all
\(x\)'s have one low \(P\) digit, since \(A[P^2]\ne0\); there are only
\(Q\) possible full \(y\)'s. Similarly the \(Q\)-arm has size at most
\(PQ\). Thus \(|B_0|\ge(R-2)PQ\).

The center realizes all orders \(PQ,PR,QR,PQR\). Indeed, if \(PQ\) were
avoided, every fixed-\(z\) slice of its high-digit \(P\times Q\) grid
would be contained in a single row or column, giving size at most
\(RQ<(R-2)PQ\). To avoid \(PR\) in the center, for each full \(y\), the
\(x\)-high digit and \(z\) cannot both differ; the resulting points lie
in a row or column and have size at most \(R\). This gives the same
contradiction; the \(QR\) case is reciprocal. Finally, if \(PQR\) were
avoided, for each occupied \(z\)-slice a point in any other nonempty
\(z\)-slice confines it to a cross of size \(P+Q-1\). There is more than
one nonempty slice since the mass exceeds \(PQ\). Then
\(|B_0|\le R(P+Q-1)<(R-2)PQ\). The strict last inequality follows from
\(R\ge7,\ P\ge3,\ Q\ge5\), since \(1/P+1/Q-1/(PQ)\le7/15<5/7\).

Orthogonality gives all four low mixed zeros of \(A\). Hence all seven
nontrivial modes on the low factor group
\(L=\mathbb Z_P\times\mathbb Z_Q\times\mathbb Z_R\) vanish; its
low-residue projection is bijective by Fourier inversion and \(m=|L|\).
This already tiles \(A\) with the high-digit subgroup. The reduction for
both members follows from the contradiction below.

\subsubsection{2. Finish using the injective
projection}\label{finish-using-the-injective-projection}

Recall that \(B[R]\ne0\) by the earlier reduction. Hence \(A\) projects
injectively on forgetting \(z\), because it avoids an order-\(R\)
difference. Also \(A[P^2Q^2]=0\): otherwise, alongside \(A[N]\ne0\), the
two prohibited difference orders would put the entire low \(P,Q\)
projection of \(B\) in a row or column, giving a proper coset. In each
low \((P,Q)\) cell of the projected \(A\), the \(0\)--\(1\) high-digit
mask therefore has vanishing primitive \(PQ\) sum. The two-prime cycle
theorem partitions a nonempty such mask into full \(P\)-lines or full
\(Q\)-lines, exclusively because opposite types intersect. But
low-residue bijectivity of \(A\) gives exactly \(R\) points in every
such projected cell. Neither \(P\) nor \(Q\) divides \(R\), a
contradiction. This proves the bilateral reduction. An alternate proof
via the missing positions of the Fourier basis is retained in separate
research notes but is not needed here.

\section{Odd nondivisors: direct modular Fourier
projection}\label{odd-nondivisors-direct-modular-fourier-projection}

Let \(P<Q\) be odd, \(R\) odd, and \(m=kPQR,\ 2\le k<P\). The proof
handles both top modes zero and a lone nonzero top separately, in every
ordering of the odd primes.

\subsection{\texorpdfstring{Actual lines and low \(P,Q\)
zeros}{Actual lines and low P,Q zeros}}\label{actual-lines-and-low-pq-zeros}

If both singleton modes vanish, the packing argument of
Section~\ref{finish-the-remaining-even-nondivisors-at-r2} (which only requires
both squared primes to be odd) forces both \(P^2Q^2\) modes zero, regardless of the low \(P,Q\)
signature. Thus both members split into actual \(P\)- and \(Q\)-lines:
for each low cell, vanishing at \(P^2Q^2\) and top vanishing make every
actual \(z\)-slice vanish at primitive \(PQ\). A nonzero low \(P\) or
\(Q\) mode in either member would forbid the corresponding actual lines
in the other, making it globally periodic, impossible since the
smaller-group spectral quotient would imply \(m\mid N\).

If instead \(A[R]\ne0\), disjoint \(R\)-slices make \(B\) cellwise pure
\(P\)- or \(Q\)-lines. Both types must occur, hence \(A[P]=A[Q]=0\). By
valuation and high-digit packing, \(A[P^2Q^2]=0\). If \(B[P]\ne0\), each
\(A\) cell is purely \(Q\)- or \(R\)-lines by \(P\)-slice disjointness.
In a pure \(R\)-line cell its projection to the high \(P,Q\) grid is a
\(0\)-\(1\) mask with zero primitive \(PQ\) evaluation. It can contain
only \(Q\)-lines in projection: a \(P\)-line would give a forbidden
actual \(P\)-difference by choosing common \(z\). Thus \(A\) would be
globally \(Q\)-periodic. Likewise \(B[Q]\ne0\) is impossible. So
\(B[P]=B[Q]=0\), and \(B[P^2Q^2]=0\) by valuation and packing. Both
\(A,B\) now have actual \(P,Q\)-line decompositions by the top zeros.
This argument did not require \(B[R]=0\).

\subsection{The mixed row must be hit}\label{the-mixed-row-must-be-hit}

Let \(S\) be either member and \(\Lambda\) the other. At least one of
\(\Lambda[PR],\Lambda[PQR],\Lambda[PQ^2R]\) vanishes. Otherwise any two
points in a fixed low \(P\) class of \(S\) whose full \(x\) and \(z\)
both differ give a prohibited difference, regardless of \(y\). In a low
\(P\) class containing a \(P\)-line, every point must share that line's
\(z\), or it could be paired with a different full \(x\) of the line.
All points must also share its low \(Q\) residue, since otherwise
pairing at the same full \(x,z\) gives order \(Q^2\), forbidden by
\(\Lambda[Q^2]\ne0\). Thus the entire low \(P\) class is one actual
\(z\)-cell and consists exclusively of \(P\)-lines. Its mass \(kQR\),
forced by \(S[P]=0\), is not divisible by \(P\). Since some \(P\)-line
must occur, this is a contradiction.

\subsection{\texorpdfstring{Projection in characteristic
\(Q\)}{Projection in characteristic Q}}\label{projection-in-characteristic-q}

Swap if necessary so \(B[R]=0\). Project \(B\) by deleting \(Q^2\),
retaining multiplicities on \(K=\mathbb Z_{P^2}\times\mathbb Z_R\). In
the algebraic closure of \(\mathbb F_Q\), the elements of order dividing
\(|K|\) are distinct roots, and Fourier inversion is available since
\(Q\nmid|K|\). A zero at any order \(dQ^e\) with \(d\mid|K|\) forces the
projected mode of order \(d\) to vanish in that field: the mask is
divisible by \(\Phi_{dQ^e}\), whose reduction for \(e\ge1\) is
\(\Phi_d^{\varphi(Q^e)}\), by Frobenius and \(Q\nmid d\). At
\(d=R,P,P^2,PR,P^2R\), the five inputs are \(B[R]=0\), \(B[P]=0\),
\(B[P^2Q^2]=0\), the preceding mixed row, and \(B[N]=0\), respectively.
This uses the idea of
\href{https://arxiv.org/html/2308.16277v4\#S3.SS3}{Fallon--Kiss--Mayeli--Somlai,
Table 1}, without its general universal-complement claim.

All projected counts are thus congruent modulo \(Q\). Their common
residue is zero because \(Q\mid m\) and \(Q\nmid|K|\). Each fiber has at
most \(Q\) points: \(A[Q^2]\ne0\) makes each fixed \(x,z\) use at most
one low \(Q\) coset. So each nonempty fiber fills its entire \(Q\)-line.
This is \(Q\)-periodicity, impossible for a nondivisor by the
smaller-group result.

\subsection{5. Both singleton modes nonzero, both top modes zero: all
odd
orderings}\label{both-singleton-modes-nonzero-both-top-modes-zero-all-odd-orderings}

The line splits, low \(P,Q\) zeros, and the mixed row of Section 2 hold.
Apply the characteristic-\(Q\) argument of Section 3 \textbf{without}
using the \(R\)-order zero. The projected Fourier coefficients vanish at
all orders having a nontrivial \(P\)-part, so the projected count,
modulo \(Q\), is independent of full \(x\) for each fixed \(z\). For
each \(z\), let \(c_z\in\{0,\ldots,Q-1\}\) denote this residue. The
bound of \(Q\) on the actual fiber counts still holds. If all \(c_z=0\),
then \(B\) is \(Q\)-periodic and impossible, exactly as before. Thus
some \(z\) has \(c_z>0\); call it a \(P\)-active layer. There every
\(x\in\mathbb Z_{P^2}\) occurs exactly \(c_z\) times, so no full
\(Q\)-line occurs there; the actual line split makes the layer
\(P\)-periodic. In particular its low \(P\) marginal is uniform.
Symmetrically, by working in characteristic \(P\), \(B\) has a
\(Q\)-active layer in which every \(y\in\mathbb Z_{Q^2}\) occurs exactly
\(d_z\) times with \(0<d_z<P\), no \(P\)-lines occur, and the low \(Q\)
marginal is uniform. Precisely the same conclusions hold for \(A\) by
symmetry.

There is no order \(PR\) difference in \(A\). If there were one,
orthogonality says the corresponding sum on \(B\) is zero. Since the
\(R\)-component of the character is primitive, the contributions
\(\alpha_z\) from the odd squared-prime coordinates in the individual
layers of \(B\) must be identical in \(z\) (cyclotomic degree \(R-1\)
over the coprime field). In a \(P\)-active layer, \(\alpha_z=0\) by its
uniform low \(P\) marginal. But in a \(Q\)-active layer the character
sum at primitive \(P\) cannot vanish, since its total \(Q^2d_z\) is not
divisible by \(P\). Contradiction. Interchanging \(P,Q\) rules out order
\(QR\).

Moreover \(B[P^2R]\ne0\): its vanishing would force the layerwise
\(P^2\) evaluations equal. A \(P\)-active layer has \(P^2\) evaluation
zero by its \(P\) periods, whereas a \(Q\)-active layer does not, since
\(P\nmid Q^2d_z\). Likewise \(B[Q^2R]\ne0\). Hence \(A\) avoids both of
these difference orders. It also avoids order \(R\) by \(B[R]\ne0\).
Consequently \textbf{a given full \(y\) may occur in at most one
\(z\)-layer of \(A\)}: if two points share \(y\) and differ in \(z\),
their order is \(R,PR\), or \(P^2R\), all forbidden. Symmetrically the
same holds for any full \(x\). But a \(P\)-active layer of \(A\)
contains every full \(x\), and a \(Q\)-active layer is a different
nonempty layer (it has the opposite pure line type). This contradicts
the uniqueness. This finishes the nondivisor argument when both top
modes vanish, for every ordering.

\subsection{6. A lone nonzero top mode is impossible at nondivisor
sizes}\label{a-lone-nonzero-top-mode-is-impossible-at-nondivisor-sizes}

Suppose \(A[N]\ne0,\ B[N]=0\), and neither set falls into the
proper-coset or periodic reductions. The low projection of \(B\) is a
cross or tetrahedron. If \(A[P]=A[Q]=0\), valuation gives
\(A[P^2],A[Q^2]\ne0\). In the cross, the central \((P,Q)\) column has
cap \(PQR\); the two noncentral arms, each at one \(z\), have cap \(PQ\)
apiece by the pure \(P^2,Q^2\) exclusions respectively, as in the
balanced Fourier missing-block proof. Thus \(|B|\le(R+2)PQ<2PQR\). In
the tetrahedron there are at most four occupied cells and a unique \(z\)
in each, giving \(|B|\le4PQ<2PQR\).

If \(A[P]\ne0\), the \(P\)-slice lemma gives only \(Q\)- or \(R\)-lines
in each cell of \(B\). In the tetrahedron every cell has one \(z\), so
\(B\) is globally \(Q\)-periodic. In a cross, if there are no
\(R\)-lines, the same holds. Otherwise only the central \((P,Q)\) column
can contain \(R\)-lines, and that column is purely \(R\)-lines. Since
pure \(P\) differences are forbidden, there is at most one such line for
each full \(y\) in that column, giving \(QR\) points at most. In the
\(P\)-arm there is at most one \(Q\)-line in each of its \(P-1\) cells,
because two such lines in the cell produce a \(P\)-difference. In the
\(Q\)-arm, each full \(x\) gives at most one \(Q\)-line: two would be at
different low \(Q\), producing an order \(Q^2\) difference, forbidden
because \(A[Q^2]\ne0\) (a \(Q\)-line already gives \(A[Q]=0\)). There
are at most \(P\) full \(x\)'s in that arm. Hence
\(|B|\le Q(R+2P-1)<2PQR\), impossible. For \(A[Q]\ne0\) the argument is
the same with the squared primes interchanged. The prior
both-nonzero-top proof handles that final top signature.

Together with Sections 1--5 and the odd-removal/divisor-size reductions
in the preceding notes, this covers the spectral-to-tiling direction for
all odd \(P,Q,R\), in any order. The balanced odd divisor is handled in
the separate balanced notes. This is a handwritten mathematical argument
and is not yet formal verification.

\section{\texorpdfstring{The even squared coordinate
\(G=\mathbb Z_4\times\mathbb Z_{Q^2}\times\mathbb Z_R\)}{The even squared coordinate G=\textbackslash mathbb Z\_4\textbackslash times\textbackslash mathbb Z\_\{Q\^{}2\}\textbackslash times\textbackslash mathbb Z\_R}}\label{the-even-squared-coordinate-gmathbb-z_4timesmathbb-z_q2timesmathbb-z_r}

Here \(Q,R\) are distinct odd primes. All proper coset and periodic
reductions use the previously established bilateral lifting. A spectral
side of size odd misses powers 2 and 4 in its zero set, so the other
side projects injectively when the \(\mathbb Z_4\) coordinate is
dropped. The earlier odd-prime coordinate removal handles all sizes that
omit \(Q\) or \(R\).

\subsection{Checkerboard conventions}\label{checkerboard-conventions}

Whenever \(A[2]\ne0,\ B[N]=0\), slicing each modular \((2,Q)\) cell of
\(B\) in the high-2 direction gives disjoint slices, so it is either
pure \(Q\)-lines, pure \(R\)-lines, or a two-box checkerboard. The
checkerboard in low cell \((u_0,v_0)\) has the form \[
 (\{x_0\}\times Y\times Z)\ \sqcup\ 
 (\{x_0+2\}\times Y^c\times Z^c),
\] where \(Y\) is a proper nonempty subset of the high-\(Q\) positions
of that cell, and \(Z\) similarly in \(\mathbb Z_R\). It supplies pure
\(Q\) and \(R\) differences since both primes are odd and at least
three. Thus \(A[Q]=A[R]=0\). Its primitive \(4Q^2\) coefficient after
ignoring \(z\) cannot vanish: the signed high-\(Q\) counts are \(+|Z|\)
on \(Y\) and \(-|Z^c|\) elsewhere, not constant. Therefore
\(B[4Q^2]\ne0\). If \(A[QR]\ne0\), each box has one side of size one
(else it supplies order \(QR\)). Since \(Q,R\ge3\), the singleton sides
are in different directions. After interchanging the two high-2
positions, the board has \(R-1\) points at one high \(Q\) digit in
\(R-1\) distinct \(z\)'s, and \(Q-1\) points at a single exceptional
\(z\), with high \(Q\) digits exactly the other ones. Its total size is
\(Q+R-2\).

\subsection{\texorpdfstring{A checkerboard and a lone top mode
\(A[N]\ne0\)}{A checkerboard and a lone top mode A{[}N{]}\textbackslash ne0}}\label{a-checkerboard-and-a-lone-top-mode-anne0}

No point of \(B\) at the opposite low parity and different low \(Q\)
residue can occur: pair it with a point of the checkerboard at a
different \(z\) to get order \(N\). If \(B\) lies in a proper coset we
are done. Otherwise there are both an opposite-parity point over \(v_0\)
and a same-parity point at some \(v\ne v_0\). All opposite-parity points
over \(v_0\) and all points at \(v\ne v_0\) must share a single \(z_*\),
by the same top exclusion. In each such modular cell, the disjoint-slice
lemma (or its fixed-\(z\) two-prime version) forces a full \(Q\)-line,
at most one since order 2 is forbidden in \(B-B\). In particular the
opposite parity over \(v_0\) is a single \(Q\)-line, and any noncentral
occupied low \(Q\) residue contains exactly \(Q\) points.

If \(m=QR\) is odd, \(A[4]\ne0\). Choose a point of the board at
\(z_*\); its full \(y\) is also on the opposite-parity \(Q\)-line at
\(z_*\), giving an order-4 difference in \(B\), impossible. If
\(m=2QR\), the noncentral occupied residue of mass \(Q\ne2R\) gives
\(B[Q]\ne0\). Then \(B[Q^2]=0\), since otherwise \(A\) would project
injectively after deleting \(Q^2\), with size at most \(4R<2QR\). But
the high-\(Q\) marginal of \(B\) over \(v_0\) is the checkerboard's
unsigned counts \(|Z|\) on \(Y\) and \(R-|Z|\) on \(Y^c\), plus one
uniformly contributed by the opposite \(Q\)-line. It is not constant
since \(R\) is odd. That contradicts \(B[Q^2]=0\). Either way a
checkerboard in an unreduced lone-top pair is impossible.

\subsection{\texorpdfstring{Both top zeros; first deal with
\(A[QR]=0\)}{Both top zeros; first deal with A{[}QR{]}=0}}\label{both-top-zeros-first-deal-with-aqr0}

In the presence of a checkerboard in \(B\) and \(A[QR]=0\), the
preceding low \(Q,R\) zeros make \(A\) uniform mod \((Q,R)\), with mass
\(m/(QR)\) in each residue pair. Since \(B[4Q^2]\ne0\), all points of
\(A\) at any fixed \(z\) must have the same low parity: if opposite
parities occur, every pair of opposite parity must be at the same low
\(Q\) residue, leaving the other residues absent. If only one parity
occurs globally, the proper-coset reduction applies. Otherwise both
occur, so each modular low \((2,Q)\) cell has at least one empty
\(z\)-slice. Its primitive \(2Q\) sums are all equal by \(A[N]=0\);
hence each vanishes. A nonempty actual \(z\)-cell contains exactly
\(m/(QR)\) points by the uniform marginal and single parity. For
\(m=QR\) this is one, which cannot vanish. For \(m=2QR\) it is two, so
two-prime Lam--Leung forces each to be a 2-line. Then \(A\) is globally
2-periodic and both tile.

\subsection{\texorpdfstring{Odd divisor \(m=QR\), both top zeros and
\(A[QR]\ne0\)}{Odd divisor m=QR, both top zeros and A{[}QR{]}\textbackslash ne0}}\label{odd-divisor-mqr-both-top-zeros-and-aqrne0}

If neither member has a checkerboard on its disjoint 2-slices (both have
odd size so both have nonzero order-2 mode), the \(Q/R\)-line split and
trace force global periodicity: two positive multiples of \(QR\) cannot
sum to \(QR\). In fact if either has no checkerboard it is already
periodic by the same argument with that side as line side. Thus we can
assume both have checkerboards. The preceding uniform case excludes
either side having zero \(QR\) mode. Both checkerboards therefore are
minimal. The checkerboard of \(A\) guarantees \(A[4Q^2]\ne0\) and
\(B[Q]=0\) by the pure \(Q\) difference. For any low \(Q\) residue
\(v\ne v_0\), opposite-parity points of \(B\) are forbidden: the
checkerboard in \(B\) covers every \(z\), so pairing at their same \(z\)
would give order \(4Q^2\) at such a point. The same-parity cell over
\(v\ne v_0\) cannot have \(R\)-lines, since the checkerboard contains a
point at each high-2 value of this parity and avoidance of \(Q^2\)
(\(A[Q^2]\ne0\)) would be violated. Its size is therefore \(0,Q,2Q\) or
\(Q+R-2\); the pure \(Q\)-line bound of two follows from avoidance of
\(QR\) (at any full \(x\), two \(Q\)-lines at different \(z\)'s give
\(QR\)). None is \(R\), contradicting \(B[Q]=0\). This closes the
remaining odd divisor bilaterally.

\subsection{\texorpdfstring{Balanced even size \(m=2QR\), both top
zeros,
\(A[QR]\ne0\)}{Balanced even size m=2QR, both top zeros, A{[}QR{]}\textbackslash ne0}}\label{balanced-even-size-m2qr-both-top-zeros-aqrne0}

Suppose \(B\) has a checkerboard, thus \(A[2]\ne0\). It is minimal, as
\(A[QR]\ne0\). In all cases \(A[Q^2]\ne0\), since \(A[Q]=0\) and
\(Q^2\nmid m\).

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\item
  \textbf{If \(B[Q]\ne0\):} the size forces \(B[Q^2]=0\), by projection
  as in the lone-top case. In the low \(Q\) residue \(v_0\), the
  high-\(Q\) marginal of the checkerboard is \(R-1\) at a distinguished
  digit and 1 elsewhere. The opposite-parity cell either contributes
  uniformly (a \(Q\)-line cell), contributes multiples of \(R\) (an
  \(R\)-line cell), or is another minimal checkerboard. Neither uniform
  contributions nor multiples of \(R\) can make the sum constant (in the
  latter case reduce modulo \(R\)). For two minimal checkerboards, some
  digit is distinguished in neither because \(Q\ge3\), giving count 2,
  while at a distinguished digit the count is at least \(R>2\). This
  contradicts \(B[Q^2]=0\).
\item
  \textbf{If \(B[Q]=0,\ B[R]\ne0\):} disjoint \(R\)-slices split \(A\)
  into actual 2- and \(Q\)-lines. If not globally pure, the trace gives
  \(R\mid |B_{u,v}|\) for each low \((2,Q)\) cell: the 2-line part of
  \(A\) has size \(2Q c\), \(0<c<R\), and the joint trace in \(B\) comes
  from these two prime periods. Also the actual 2-lines force
  \(B[2]=0\). The board size \(Q+R-2\) is a multiple of \(R\) and at
  most \(2R\) (the mass in \(v_0\)), forcing \(Q=R+2\). For every
  \(v\ne v_0\), the cell of the same parity as the board has no
  \(R\)-lines, since each of its high-2 positions occurs at some \(z\)
  in the board and \(Q^2\) is forbidden. Its possible masses
  \(0,Q,2Q,Q+R-2\), divisible by \(R\), are then only \(0,2R\).
  Including \(v_0\), the entire board parity thus has mass a multiple of
  \(2R\), contrary to \(B[2]=0\) which gives mass \(QR\) with \(Q\) odd.
\item
  \textbf{If \(B[Q]=B[R]=B[2]=0\):} \(B[4],B[Q^2]\ne0\) by valuation. If
  \(B[4Q^2]=0\) too, combining it with \(B[N]=0\) makes each actual
  \(z\)-cell primitive-\(2Q\) vanishing. Since \(A[2]\ne0\) forbids
  2-lines, \(B\) would be globally \(Q\)-periodic (in particular no
  checkerboard). If \(B[4Q^2]\ne0\), equality in the test
  \((1+u_2)(1+u_Q)\), whose origin is \(2Q=N/m\), forces
  \(A[4]=A[Q^2]=0\). Thus \(A[Q]\ne0\) by valuation. Disjoint
  \(Q\)-slices then split \(B\) into 2- or \(R\)-lines, and its 2-lines
  are forbidden, again impossible.
\item
  \textbf{If \(B[Q]=B[R]=0,\ B[2]\ne0\):} if \(A\) also has a
  checkerboard its \(4Q^2\) evaluation is nonzero. Then for \(v\ne v_0\)
  the opposite parity of \(B\) is empty by pairing with the board at the
  same \(z\), and the same parity cell has no \(R\)-lines, as in the odd
  case. Its possible sizes \(0,Q,2Q,Q+R-2\) must equal \(2R\), forcing
  \(Q=R+2\). But the board at \(v_0\) then already has \(2R\) points,
  leaving no opposite parity there either, a proper coset. If \(A\) has
  no checkerboard, its disjoint 2-slices give pure \(Q,R\) line types.
  Mixedness gives \(|A_Q|=|A_R|=QR\), so the joint mod-\((Q,R)\) trace
  on \(B\) says every such slice has even size. In \(v_0\), the board
  contributes odd size at exactly \(R-1\) values of \(z\). The opposite
  parity cell must have the same odd-support pattern. If it is
  \(R\)-lines there is a constant parity pattern, not possible. If it is
  \(Q\)-lines the odd support has at most two points (at most one line
  at each of the two full \(x\) values by avoidance of \(QR\), and no
  collision at any \(z\) by avoidance of 2); the only possible \(R=3\)
  requires two lines, and the combined mass with the board is
  \(3Q+1>2R\). If it too is a checkerboard, the combined mass is
  \(2(Q+R-2)>2R\). Both contradict \(B[Q]=0\).
\end{enumerate}

Thus balanced checkerboards cause no remaining case.

\subsection{Completing the even-square reductions outside
checkerboards}\label{completing-the-even-square-reductions-outside-checkerboards}

At even size, with \(Q,R\mid m\), the size bound \(m\le N/s\) whenever
\(s^2\nmid m\) for a square prime \(s\) (from the pure-order-tree bound)
gives \(m=2QR\) or a prime-power-coindex divisor. The latter is already
handled. For \(m=2QR\), the checkerboard-free balanced arguments in
Sections~\ref{other-singleton-orders-balanced-size-and-both-top-modes-zero}
and~\ref{lone-nonzero-top-at-balanced-size-with-odd-squared-primes} apply with
\(P=2\): in particular the disjoint-slice proof when
slicing the order-2 direction now gives pure \(Q,R\) lines rather than
an exceptional checkerboard. The nonzero low singleton and the
crossed-signature arguments, and the lone-top cases with a nonzero low
square-prime mode, use only these line conclusions and remain valid at
2. The low-all-zero lone-top case with \(R<Q\) was handled in
Section~\ref{balanced-low-zero-signature-where-the-singleton-is-not-largest}. For \(R>Q\), the balanced Fourier
missing-block proof applies with the following changes in its elementary
center bounds. The tetrahedron cap is \(4PQ<PQR\), since \(R\ge5\). The
center lower bound \((R-2)2Q>RQ\) holds. If order \(PQR\) were avoided
in the center, its mass would be at most \(RQ\): on the \(2\times Q\)
grid, if a slice has at least two points in one row, all other slices
are confined to that row. If the first slice has a point in the other
row, every other slice is confined to at most that point's column, for
total at most \(2Q\) if both rows have at least two points (all other
slices empty), or \(Q+1+(R-1)=Q+R\) if the other row has size one. All
these bounds are at most \(RQ\); if no row in any slice has two points,
use \(2R\). Hence the required mixed low zeros follow. And
\(R(P+Q-1)>2PQ\) also holds at \(P=2\), since \(Q\ge3,\ R>Q\). The rest
of the missing-block proof is unchanged.

For odd \(m\), if \(Q,R\mid m\), injection after deleting 4 gives
\(m\le Q^2R\). The size \(Q^2R\) is the saturated projection, so tiles.
At the remaining sizes \(m=kQR\), \(k\) is odd and \(k<Q\). The odd
divisor \(k=1\) was handled above. For \(k\ge3\), use the following
direct argument.

Let \(P=2\), \(m=kQR\) with \(3\le k<Q\) odd, and take proper-coset and
periodic signatures out. After the both-top-nonzero reduction, assume
\(A[N]\ne0,B[N]=0\) for contradiction. The proof of ``A checkerboard and
a lone top mode'' excludes a checkerboard for \textbf{every odd size},
not merely \(m=QR\): the opposite-parity \(Q\)-line at the central low
\(Q\) residue supplies an order-4 difference with the checkerboard, and
this only uses \(A[4]\ne0\) from oddness.

Since \(A[2]\ne0\), the remaining cells of \(B\) are pure \(Q\)- or
\(R\)-lines. A tetrahedron would be globally \(Q\)-periodic. In a cross,
only the central low \((2,Q)\) column admits \(R\)-lines; if none occur,
periodicity follows again. The center is thus pure \(R\)-lines and has
cap \(QR\), since two lines there at the same full \(y\) would give
order 2. The low-2 arm has only one noncentral cell, so contains at most
one \(Q\)-line by the same order-2 exclusion. In the low-\(Q\) arm each
full \(x\) supports at most one \(Q\)-line: any \(Q\)-line gives
\(A[Q]=0\), so \(A[Q^2]\ne0\) as \(Q\nmid k\), and two distinct
low-\(Q\) lines at the same \(x,z\) would give order \(Q^2\). There are
only two full \(x\)'s along that arm. Thus \(|B|\le Q(R+3)<3QR\),
impossible. This forces both top modes zero without the Python
certificate.

With both top modes zero, the remaining argument is: a zero of \(A\) at
\(Q^2\) would give \(A[Q]\ne0\), so \(B\) decomposes into 2- and
\(R\)-lines. Both types would force \(|B|\) even by the trace lemma, and
one type gives forbidden periodicity. Hence both \(Q^2\) modes are
nonzero. Since both 4-modes are nonzero at odd size, high-digit packing
then gives both \(4Q^2\) modes zero. Actual \(z\)-cells split into 2- or
\(Q\)-lines, but odd size gives both 2-modes nonzero, prohibiting
2-lines and forcing \(Q\)-periodicity. Thus the odd-size even-square
branch also has a proof without algebraic certificate scripts.


\begin{thebibliography}{9}
\bibitem{LamLeung2000} T. Y. Lam and K. H. Leung, On vanishing sums of roots of unity, J. Algebra 224 (2000), 91--109.
\bibitem{CM1999} E. M. Coven and A. Meyerowitz, Tiling the integers with translates of one finite set, J. Algebra 212 (1999), 161--174.
\bibitem{LLmethods} I. \L{}aba and I. Londner, Combinatorial and harmonic-analytic methods for integer tilings, \url{https://arxiv.org/abs/2106.14042}, Corollary 6.2.
\bibitem{LLodd} I. \L{}aba and I. Londner, The Coven--Meyerowitz tiling conditions for 3 odd prime factors, \url{https://arxiv.org/abs/2106.14044}.
\bibitem{LLeven} I. \L{}aba and I. Londner, The Coven--Meyerowitz tiling conditions for 3 prime factors: the even case, \url{https://arxiv.org/abs/2207.11809}.
\bibitem{SomlaiP2QR} G. Somlai, Spectral sets in \(\mathbb Z_{p^2qr}\) tile, Discrete Anal. 2023:5, \url{https://arxiv.org/abs/1907.04398v3}.
\bibitem{KMSVDiscrete} G. Kiss, R.-D. Malikiosis, G. Somlai and M. Vizer, On the discrete Fuglede and Pompeiu problems, \url{https://arxiv.org/abs/1807.02844}.
\bibitem{MalikiosisCyclic} R.-D. Malikiosis, On the structure of spectral and tiling subsets of cyclic groups, Forum Math. Sigma 10 (2022), e23, \url{https://doi.org/10.1017/fms.2022.14}.
\end{thebibliography}
\end{document}